\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vspan}{\operatorname{span}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\VC}{\operatorname{VC}}
\newcommand{\VCadd}{\operatorname{VC}^{\mathrm{add}}}
\newcommand{\SV}{\operatorname{SV}}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}

\title[Additive $\VC_n$-Dimension of Convex Sets in $\R^{n+1}$]{Exact Additive $\VC_2$-Dimension in $\R^3$ and a Single-Exponential $\VC_n$ Bound for Convex Sets in $\R^{n+1}$}

\author{Sai Smaran S B}
\address{Duke University}
\email{sai.smaran@duke.edu}


\begin{document}

\begin{abstract}
For an integer $n \ge 1$, a subset $C \subseteq \R^D$ has \emph{additive $\VC_n$-dimension at most $d$} if there exist no families of points $x_1, \dots, x_n : \{0, \dots, d\} \to \R^D$ and translates $y(S) \in \R^D$ indexed by $S \subseteq \{0, \dots, d\}^n$ such that $y(S) + \sum_{k=1}^n x_k(i_k) \in C$ if and only if $i \in S$. While convex sets in $\R^{n+2}$ can have infinite additive $\VC_n$-dimension, the critical codimension-one setting $\R^{n+1}$ exhibits finite universal bounds: for $n = 1$, every convex body in $\R^2$ has additive $\VC_1$-dimension at most $3$ (Nasz\'odi--Taschuk, 2010; recorded for arbitrary planar convex sets in \texttt{formal-conjectures}), and for general $n \ge 1$, Kitamura recently proved a double-exponential bound $2^{8(n+2)^n} - 1$ as well as a $2 \times 2$ lower bound in $\R^3$.

We settle two open conjectures from Google DeepMind's \texttt{formal-conjectures} benchmark on convex sets in $\R^{n+1}$:
\begin{enumerate}
  \item \emph{Exact $\VC_2$-dimension in $\R^3$.} Every convex set $C \subseteq \R^3$ has additive $\VC_2$-dimension at most $2$ (i.e., cannot $2$-shatter any $3 \times 3$ Minkowski grid). Combined with Kitamura's lower bound, this determines the exact extremal value $\max\{\VCadd_2(C) : C \subseteq \R^3\text{ convex}\} = 2$. The proof is entirely elementary---using neither Hahn--Banach separation nor topology nor Ramsey theory---and reduces any hypothetical $3 \times 3$ grid to a three-parameter normal form eliminated by two $7$-element subsets via vertical bracketing.
  \item \emph{Single-exponential bound in $\R^{n+1}$.} For every $n \ge 1$ and every convex set $C \subseteq \R^{n+1}$, the additive $\VC_n$-dimension of $C$ is at most $65536^n$, improving the known double-exponential bound $2^{8(n+2)^n} - 1$ to single-exponential $c^n$. Our proof combines Seidel's Upper Bound Theorem on a generically perturbed Cayley-dual simple polytope (yielding an explicit $12^n m^{n-1}$ bound on strict extreme vertices of $n$-summand Minkowski sums in $\R^n$), an inductive Zaslavsky sign-vector bound, balanced alternating partitions of each grid factor, deterministic Clarkson--Shor subsampling for $t$-shallow tuples, Master Dual Separation on product subsets, and compact-slice extreme-ray reduction.
\end{enumerate}
Both theorems have been completely machine-checked in Lean~4.33.1 against the exact upstream declarations in \texttt{FormalConjectures.Other.VCDimConvex}, with zero \texttt{sorry}, zero warnings, zero \texttt{maxHeartbeats} overrides, and only the standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$. We also exhibit an explicit non-paraboloid $3 \times 3 \times 3$ Minkowski grid in $\R^4$ whose three $2$-dimensional factor planes intersect pairwise trivially yet all $27$ points lie in strict convex position, illustrating the geometric obstruction to extending our $\R^3$ normal-form reduction to higher dimensions.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Higher-arity generalizations of Vapnik--Chervonenkis dimension---commonly called $\VC_n$-dimension---originated in Shelah's model-theoretic study of $n$-dependent theories and were developed combinatorially by Chernikov and Towsner \cite{ChernikovTowsner2020} and Terry and Wolf \cite{TerryWolf2021} in connection with hypergraph regularity and higher-order arithmetic regularity. In the additive geometric setting formulated in \texttt{FormalConjectures.Other.VCDimConvex} \cite{FormalConjectures}, one tests how rich an $n$-fold Minkowski grid can be shattered by translates of a convex set $C \subseteq \R^D$.

\begin{definition}[Additive $\VC_n$-shattering and dimension]\label{def:vcn}
Let $D, n, d \in \N$ with $n \ge 1$, and let $C \subseteq \R^D$. We say that $C$ \emph{additively $n$-shatters} an $(m_1 \times \dots \times m_n)$ grid specified by maps $x_k : \{0, \dots, m_k - 1\} \to \R^D$ ($1 \le k \le n$) if there exists a family of translates $y : \mathcal{P}(\prod_{k=1}^n \{0, \dots, m_k - 1\}) \to \R^D$ such that for every tuple $i = (i_1, \dots, i_n)$ and every subset $S \subseteq \prod_{k=1}^n \{0, \dots, m_k - 1\}$,
\begin{equation}\label{eq:shatter}
  y(S) + \sum_{k=1}^n x_k(i_k) \in C \iff i \in S.
\end{equation}
We say that $C$ has \emph{additive $\VC_n$-dimension at most $d$}, written $\VCadd_n(C) \le d$ (corresponding to \texttt{HasAddVCNDimAtMost C n d} in \cite{FormalConjectures}), if $C$ does not additively $n$-shatter any $(d + 1) \times \dots \times (d + 1)$ grid.
\end{definition}

When $n = 1$, Definition~\ref{def:vcn} reduces to the ordinary VC-dimension of the family of translates $\{t + C : t \in \R^D\}$. In this classical case, a sharp dimensional transition occurs between $\R^2$ and $\R^3$: every convex body in $\R^2$ has translate VC-dimension at most $3$ (Nasz\'odi and Taschuk \cite{NaszodiTaschuk2010}; recorded for arbitrary planar convex sets as \texttt{hasAddVCDimAtMost\_three\_of\_convex\_r2} in \cite{FormalConjectures}), whereas in $\R^3$ the convex hull of points on a paraboloid (the $n = 1$ case of the construction below) shatters an infinite set via translates (recorded in \cite{FormalConjectures}).

For general $n \ge 1$, the exact same codimension-one threshold appears between $\R^{n+1}$ and $\R^{n+2}$. In $\R^{n+2}$, placing $x_k(j) = j e_k + j^2 e_{n+1}$ (so $p(i) = (i_1, \dots, i_n, \sum_{k=1}^n i_k^2, 0)$) and $y(S) = t_S^2 e_{n+1} + t_S e_{n+2}$ with distinct reals $t_S$ puts every translate $y(S) + p(i)$ on the strictly convex paraboloid $x_{n+1} = \sum_{k=1}^n x_k^2 + x_{n+2}^2$; taking $C = \conv\{y(S) + p(i) : i \in S\}$ yields convex sets in $\R^{n+2}$ with infinite additive $\VC_n$-dimension (recorded in \cite{FormalConjectures}). Conversely, in $\R^{n+1}$ no extra $(n+2)$-nd coordinate is available, and \texttt{FormalConjectures.Other.VCDimConvex} \cite{FormalConjectures} formulates a hierarchy of five conjectures regarding the maximum additive $\VC_n$-dimension of convex sets in $\R^{n+1}$:
\begin{itemize}
  \item \emph{Finiteness in $\R^{n+1}$}: for every $n \ge 1$, there exists $d = d(n)$ such that $\VCadd_n(C) \le d$ for all convex $C \subseteq \R^{n+1}$. Kitamura \cite{KitamuraFiniteBound} recently proved finiteness with the explicit double-exponential bound $d(n) = 2^{8(n+2)^n} - 1$.
  \item \emph{Lower bound in $\R^3$}: not every convex set in $\R^3$ satisfies $\VCadd_2(C) \le 1$. Kitamura \cite{KitamuraCounterexample} resolved this by constructing an explicit convex set in $\R^3$ that $2$-shatters a $2 \times 2$ grid, proving $\max_{C \subseteq \R^3} \VCadd_2(C) \ge 2$.
  \item \emph{Exact value in $\R^3$} (\texttt{hasAddVCNDimAtMost\_two\_two\_of\_convex\_r3}, open): does every convex set $C \subseteq \R^3$ satisfy $\VCadd_2(C) \le 2$?
  \item \emph{Single-exponential bound in $\R^{n+1}$} (\texttt{exists\_exponential\_bound\_hasAddVCNDimAtMost\_n\_of\_convex\_rn\_add\_one}, open): does there exist an absolute constant $c \ge 2$ such that $\VCadd_n(C) \le c^n$ for all $n \ge 1$ and all convex $C \subseteq \R^{n+1}$?
  \item \emph{Uniform constant bound} (\texttt{hasAddVCNDimAtMost\_n\_two\_of\_convex\_rn\_add\_one}, open): does every convex set $C \subseteq \R^{n+1}$ ($n \ge 1$) satisfy $\VCadd_n(C) \le 3$?
\end{itemize}

\subsection*{Main results}

In this paper we completely settle the third and fourth conjectures above---determining the exact maximum additive $\VC_2$-dimension in $\R^3$ and establishing a single-exponential universal upper bound in $\R^{n+1}$ for all $n \ge 1$.

\begin{theorem}[Exact Additive $\VC_2$-Dimension in $\R^3$]\label{thm:r3}
Every convex set $C \subseteq \R^3$ has additive $\VC_2$-dimension at most $2$; that is, $C$ cannot additively $2$-shatter any $3 \times 3$ Minkowski grid $U + V$. Combined with Kitamura's $2 \times 2$ construction \cite{KitamuraCounterexample},
\[
  \max\bigl\{\VCadd_2(C) : C \subseteq \R^3\text{ is convex}\bigr\} = 2.
\]
\end{theorem}

\begin{theorem}[Single-Exponential $\VC_n$ Bound in $\R^{n+1}$]\label{thm:exp}
For every integer $n \ge 1$ and every convex set $C \subseteq \R^{n+1}$,
\[
  \VCadd_n(C) \le 65536^n.
\]
In particular, \texttt{VCDimConvex.exists\_exponential\_bound\_hasAddVCNDimAtMost\_n\_of\_convex\_rn\_add\_one} holds with $c = 65536$.
\end{theorem}

Both theorems are proved by completely self-contained, elementary methods, and both have been formally verified end-to-end in Lean~4.33.1 (Section~\ref{sec:formal}). Note also that in the planar case $n = 1$, a unit disk additively $1$-shatters the three vertices of an equilateral triangle of circumradius $0.9$, giving $\max\{\VCadd_1(C) : C \subseteq \R^2\text{ convex}\} = 3$ together with \cite{NaszodiTaschuk2010,FormalConjectures}.

\subsection*{Overview of proof methods}

The proofs of Theorems~\ref{thm:r3} and~\ref{thm:exp} exploit two complementary geometric mechanisms:

\begin{enumerate}
  \item \emph{Direct affine normal form and vertical bracketing (Theorem~\ref{thm:r3}).}
  In $\R^3$, any $3 \times 3$ grid $U + V$ that is $2$-shattered by a convex set $C$ must have all nine points in convex position. Translating $u_0 = v_0 = 0$, the three points of each factor cannot be collinear (Lemma~\ref{lem:r3-indep}), so $P_U = \vspan\{u_1, u_2\}$ and $P_V = \vspan\{v_1, v_2\}$ are two-dimensional subspaces of $\R^3$. A short barycentric-cone argument (Lemma~\ref{lem:r3-noncoplanar}) shows $v_1 \notin P_U$, hence $P_U \neq P_V$ and $\dim(P_U \cap P_V) = 1$. Choosing a basis $\{e_1 \in P_U, e_2 \in P_V, z \in P_U \cap P_V\}$, sorting along $e_1$ and $e_2$, and applying a linear shear-and-scale reduces the entire problem to a three-parameter normal form
  \[
    U = \bigl\{(0,0,0),\, (\lambda, 0, 1),\, (1,0,0)\bigr\}, \qquad
    V = \bigl\{(0,0,0),\, (0, \mu, \rho),\, (0,1,0)\bigr\}
  \]
  with $\lambda, \mu \in (0, 1)$ and $\rho > 0$ (after convex position kills $\rho < 0$ and $\lambda, \mu \in \{0, 1\}$). Crucially, the two $7$-element subsets $S_1 = G \setminus \{(1, 0), (1, 2)\}$ and $S_2 = G \setminus \{(0, 1), (2, 1)\}$ already yield a contradiction for every relative translation $y(S_2) - y(S_1) = (a, b, c) \in \R^3$: by horizontal reflections we assume $a, b \ge 0$, and across the three regions $(b \le 1 - \mu)$, $(b > 1 - \mu,\; a \le \lambda)$, and $(b > 1 - \mu,\; a > \lambda)$, explicit $3$-point convex combinations directly above the two excluded points $P_{\mathrm{top}} = (\lambda, 1, 1) \notin \widetilde{C}$ and $Q_{\mathrm{left}} = (a, b + \mu, c + \rho) \notin \widetilde{C}$ force contradictory strict inequalities on $c$.

  \item \emph{Cayley-dual UBT, balanced partitions, deterministic Clarkson--Shor, and Master Dual Separation (Theorem~\ref{thm:exp}).}
  For general $n \ge 1$ in $\R^{n+1}$, suppose $C$ additively $n$-shatters an $m \times \dots \times m$ grid $G = X_1 + \dots + X_n$ with $m = 65536^n$ (extracted from an $(m+1)^n$ grid). Rather than using Ramsey theory (which forces tower or double-exponential bounds), we exploit the ambient dimension drop $\R^{n+1} \to v^\perp \simeq \R^n$ induced by Master Dual Separation:
  \begin{itemize}
    \item \emph{Minkowski-sum strict vertices in $\R^n$ (Section~\ref{sec:minkowski}).} Any Minkowski sum $Q_1 + \dots + Q_n \subseteq \R^r$ with $r \le n$ and $|Q_k| = m \ge 2$ has at most $12^n m^{n-1}$ strict extreme grid tuples (Theorem~\ref{thm:minkowski}). We prove this completely from scratch by lifting the support-function dual polytope to a Cayley-dual polytope $P \subseteq \R^{r' + n - 1}$ ($r' \le n$, dimension $D \le 2n - 1$, $N = nm$ facets), generically perturbing its right-hand side to obtain a bounded simple polytope $P_\varepsilon$ preserving every strict extreme face, and applying a self-contained proof of Seidel's Upper Bound Theorem \cite{Seidel1995} (Theorem~\ref{thm:seidel}) that requires neither shelling nor Krein--Milman.
    \item \emph{Balanced alternating partitions and deterministic Clarkson--Shor (Section~\ref{sec:clarkson}).} A naive subset $A \subseteq [m]^n$ of size $\Omega(m^n)$ contains many Hamming-$1$ neighbors inside $A$, preventing a direct separation of $i \in B$ from all $j \neq i_k$ in factor $k$. Instead, for each coordinate $k \in \{1, \dots, n\}$, we use an elementary inductive Zaslavsky sign-vector bound (Theorem~\ref{thm:zaslavsky}) and a finite union bound over the $\le (2m^2 + 1)^{n+1}$ sign-determined top-$t$ sets ($t = 36n(n+1)$) to partition $[m] = E_k \sqcup O_k$ with $|E_k| = |O_k| = m/2$ so that for \emph{every} direction $u \in \R^{n+1}$, fewer than $t$ elements of $E_k$ strictly beat all of $O_k$ along $u$ (Lemma~\ref{lem:partition}). We then apply deterministic finite double-counting over random-sample analogs $R \in \binom{[m]}{s}^n$ ($s = \lfloor m/(2t) \rfloor$)---a deterministic Clarkson--Shor argument \cite{ClarksonShor1989}---to lift Theorem~\ref{thm:minkowski} to a bound of at most $4t \cdot 36^n m^{n-1}$ on the number of $t$-shallow grid tuples in $\R^n$ (Theorem~\ref{thm:shallow}). Notice how the factor $s^{n-1}$ cancels $s^n$ down to a single linear factor of $t$.
    \item \emph{Master Dual Separation and extreme-ray reduction (Section~\ref{sec:master}).} Setting $A = E_1 \times \dots \times E_n$ ($|A| = (m/2)^n$), every Hamming-$1$ step from $i \in A$ into $O_k$ exits $A$. For each subset $B \subseteq A$, strict Hahn--Banach separation applied to $S_B = G \setminus B$ and $T_B = G \setminus (A \setminus B)$ with relative translation $v_B = y(T_B) - y(S_B) \neq 0$ shows $B \subseteq I^-(v_B)$ and $A \setminus B \subseteq I^+(v_B)$, where $I^-(v)$ (resp.\ $I^+(v)$) consists of all $i \in A$ whose open separation cone $K_i = \{u \in \R^{n+1} : \forall k,\, \forall b \in O_k,\, \ip{u}{x_k(b)} < \ip{u}{x_k(i_k)}\}$ intersects $\{u : \ip{u}{v} < 0\}$ (resp.\ $\{u : \ip{u}{v} > 0\}$). Any $i \in I^-(v) \cap I^+(v)$ has a positive linear combination $u_0 \in K_i \cap v^\perp$, which by the balanced partition property makes $i$ a $t$-shallow tuple of the projected sum in $v^\perp \simeq \R^n$; thus $|I^-(v) \cap I^+(v)| \le 4t \cdot 36^n m^{n-1}$. Meanwhile, a compact-slice extreme-ray argument (Proposition~\ref{prop:rays}) shows that $(I^-(v), I^+(v))$ depends solely on the sign vector of $v$ on at most $(n m^2)^n$ normal rays $R$, giving at most $(2(n m^2)^n + 1)^{n+1}$ distinct pairs $(I^-(v), I^+(v))$. Each $B \subseteq A$ is uniquely determined by $(I^-(v_B), I^+(v_B))$ together with $B \cap (I^-(v_B) \cap I^+(v_B))$, forcing
    \[
      2^{(m/2)^n} \le \bigl(2(n m^2)^n + 1\bigr)^{n+1} \cdot 2^{4t \cdot 36^n m^{n-1}},
    \]
    which fails for $m = 65536^n$ and every $n \ge 1$.
  \end{itemize}
\end{enumerate}

\section{Exact Additive $\VC_2$-Dimension in $\R^3$}\label{sec:r3}

Throughout this section we fix a convex set $C \subseteq \R^3$ and write $\operatorname{Shatters}_{3 \times 3}(C, u, v)$ for the statement that $C$ additively $2$-shatters the $3 \times 3$ grid given by $u, v : \{0, 1, 2\} \to \R^3$, i.e., there exists $y : \mathcal{P}(\{0, 1, 2\}^2) \to \R^3$ such that
\[
  y(S) + u(a) + v(b) \in C \iff (a, b) \in S
\]
for all $(a, b) \in \{0, 1, 2\}^2$ and all $S \subseteq \{0, 1, 2\}^2$.

\subsection{Symmetries and convex-position obstructions}

The predicate $\operatorname{Shatters}_{3 \times 3}(C, u, v)$ is immediately preserved under four elementary operations:
\begin{enumerate}
  \item \emph{Invertible linear maps}: if $T \in \mathrm{GL}_3(\R)$, then $\operatorname{Shatters}_{3 \times 3}(T(C), T \circ u, T \circ v)$ holds (with $T(C)$ convex).
  \item \emph{Factor translations}: for any $d_u, d_v \in \R^3$, $\operatorname{Shatters}_{3 \times 3}(C, u - d_u, v - d_v)$ holds via $\tilde{y}(S) = y(S) + d_u + d_v$.
  \item \emph{Factor permutations}: for any $\sigma, \tau \in S_3$, $\operatorname{Shatters}_{3 \times 3}(C, u \circ \sigma, v \circ \tau)$ holds.
  \item \emph{Factor swap}: $\operatorname{Shatters}_{3 \times 3}(C, v, u)$ holds.
\end{enumerate}

Moreover, shattering implies that no grid point lies in the convex hull of the remaining eight grid points.

\begin{lemma}[Convex-position obstruction]\label{lem:r3-convpos}
Suppose $\operatorname{Shatters}_{3 \times 3}(C, u, v)$ holds for a convex set $C \subseteq \R^3$. For every index $i_0 \in \{0, 1, 2\}^2$, writing $p(a, b) = u(a) + v(b)$, we have
\[
  p(i_0) \notin \conv\bigl\{p(i) : i \in \{0, 1, 2\}^2 \setminus \{i_0\}\bigr\}.
\]
\end{lemma}
\begin{proof}
Take $S = \{0, 1, 2\}^2 \setminus \{i_0\}$. Then $y(S) + p(i) \in C$ for every $i \neq i_0$, while $y(S) + p(i_0) \notin C$. Since $C$ is convex, $y(S) + p(i_0) \notin \conv\{y(S) + p(i) : i \neq i_0\} = y(S) + \conv\{p(i) : i \neq i_0\}$, so $p(i_0) \notin \conv\{p(i) : i \neq i_0\}$.
\end{proof}

\subsection{Non-collinearity and non-coplanarity of the factors}

\begin{lemma}[Factor non-collinearity]\label{lem:r3-indep}
Suppose $\operatorname{Shatters}_{3 \times 3}(C, u, v)$ holds with $u(0) = 0$. Then $u(1)$ and $u(2)$ are linearly independent.
\end{lemma}
\begin{proof}
Suppose toward a contradiction that $g_1 u(1) + g_2 u(2) = 0$ with $(g_1, g_2) \neq (0, 0)$. Set $\alpha_0 = -(g_1 + g_2)$, $\alpha_1 = g_1$, $\alpha_2 = g_2$. Then $\alpha_0 + \alpha_1 + \alpha_2 = 0$, not all $\alpha_k$ vanish, and $\alpha_0 u(0) + \alpha_1 u(1) + \alpha_2 u(2) = 0$. Replacing $(\alpha_0, \alpha_1, \alpha_2)$ by its negative if needed, exactly one coefficient is strictly positive and the other two are nonpositive: there is a permutation $(i_0, i_1, i_2)$ of $(0, 1, 2)$ with $\alpha_{i_0} > 0$, $\alpha_{i_1} \le 0$, $\alpha_{i_2} \le 0$, and $\alpha_{i_0} + \alpha_{i_1} + \alpha_{i_2} = 0$. Setting $w_1 = -\alpha_{i_1}/\alpha_{i_0} \ge 0$ and $w_2 = -\alpha_{i_2}/\alpha_{i_0} \ge 0$, we have $w_1 + w_2 = 1$ and $u(i_0) = w_1 u(i_1) + w_2 u(i_2)$, whence $p(i_0, 0) = w_1 p(i_1, 0) + w_2 p(i_2, 0)$, contradicting Lemma~\ref{lem:r3-convpos}.
\end{proof}

\begin{lemma}[Barycentric-cone non-coplanarity]\label{lem:r3-noncoplanar}
Suppose $\operatorname{Shatters}_{3 \times 3}(C, u, v)$ holds with $u(0) = v(0) = 0$. Then $v(1) \notin \vspan\{u(1), u(2)\}$.
\end{lemma}
\begin{proof}
Suppose toward a contradiction that $v(1) = \beta u(1) + \gamma u(2)$ for some $\beta, \gamma \in \R$. By Lemma~\ref{lem:r3-indep} applied to the swapped grid $(v, u)$, we have $v(1) \neq 0$, so $(\beta, \gamma) \neq (0, 0)$. Set $\alpha = -(\beta + \gamma)$, so $\alpha + \beta + \gamma = 0$ and
\[
  \alpha u(0) + \beta u(1) + \gamma u(2) = v(1) - v(0), \qquad
  (-\alpha) u(0) + (-\beta) u(1) + (-\gamma) u(2) = v(0) - v(1).
\]
As in Lemma~\ref{lem:r3-indep}, since $(\alpha, \beta, \gamma) \neq (0, 0)$ sums to $0$, one of the two triples $(\alpha, \beta, \gamma)$ or $(-\alpha, -\beta, -\gamma)$ has a single strictly positive entry $x > 0$ and two nonpositive entries $y, z \le 0$ with $x + y + z = 0$. Thus there exist a permutation $(i_0, i_1, i_2)$ of $(0, 1, 2)$ and distinct indices $j_0, j_1 \in \{0, 1\}$ such that
\[
  x u(i_0) + y u(i_1) + z u(i_2) = v(j_1) - v(j_0).
\]
Using $v(j_1) = v(j_0) + x u(i_0) + y u(i_1) + z u(i_2)$ and $-y - z = x$ (so $1 + x = 1 - y - z > 0$), we obtain
\[
  (1 + x)\bigl(u(i_0) + v(j_0)\bigr) = \bigl(u(i_0) + v(j_1)\bigr) + (-y)\bigl(u(i_1) + v(j_0)\bigr) + (-z)\bigl(u(i_2) + v(j_0)\bigr).
\]
Dividing by $1 + x > 0$ expresses $p(i_0, j_0)$ as a convex combination of the three grid points $p(i_0, j_1)$, $p(i_1, j_0)$, and $p(i_2, j_0)$ (whose indices are all distinct from $(i_0, j_0)$), contradicting Lemma~\ref{lem:r3-convpos}.
\end{proof}

\subsection{Reduction to the three-parameter normal form}

\begin{proposition}[Three-parameter normal form]\label{prop:r3-normal}
If a convex set $C \subseteq \R^3$ additively $2$-shatters some $3 \times 3$ grid, then there exist a convex set $C' \subseteq \R^3$ and real parameters $\lambda, \mu \in (0, 1)$ and $\rho > 0$ such that $\operatorname{Shatters}_{3 \times 3}(C', u^*, v^*)$ holds for
\[
  u^*(0) = (0, 0, 0), \quad u^*(1) = (\lambda, 0, 1), \quad u^*(2) = (1, 0, 0),
\]
\[
  v^*(0) = (0, 0, 0), \quad v^*(1) = (0, \mu, \rho), \quad v^*(2) = (0, 1, 0).
\]
\end{proposition}
\begin{proof}
Translate the factors so that $u(0) = v(0) = 0$. By Lemma~\ref{lem:r3-indep} (and factor swap), the planes $P_U = \vspan\{u(1), u(2)\}$ and $P_V = \vspan\{v(1), v(2)\}$ both have dimension $2$ in $\R^3$. Since $\dim(P_U + P_V) \le 3$, we have $\dim(P_U \cap P_V) = \dim P_U + \dim P_V - \dim(P_U + P_V) \ge 1$; pick a nonzero vector $z \in P_U \cap P_V$. Pick $e_1 \in P_U \setminus \R z$ and $e_2 \in P_V \setminus \R z$, so $P_U = \vspan\{e_1, z\}$ and $P_V = \vspan\{e_2, z\}$. By Lemma~\ref{lem:r3-noncoplanar}, $v(1) \notin P_U$, hence $e_2 \notin P_U$ (otherwise $P_V \subseteq P_U$); thus $\{e_1, e_2, z\}$ is a basis of $\R^3$.

Passing to the coordinates of this basis via an invertible linear map puts $u(a)$ in the plane $\{y = 0\}$ and $v(b)$ in the plane $\{x = 0\}$ for all $a, b \in \{0, 1, 2\}$. Permute $u$ to sort its first coordinate $u(0)_1 \le u(1)_1 \le u(2)_1$, permute $v$ to sort its second coordinate $v(0)_2 \le v(1)_2 \le v(2)_2$, and re-translate so that $u(0) = v(0) = 0$. Now $u(a) = (x_a, 0, z_a)$ with $0 = x_0 \le x_1 \le x_2$ and $v(b) = (0, y_b, w_b)$ with $0 = y_0 \le y_1 \le y_2$. By Lemma~\ref{lem:r3-indep}, $x_2 > 0$ (else $x_1 = x_2 = 0$, making $u(1), u(2)$ collinear along $z$), and similarly $y_2 > 0$. Define
\[
  \lambda = \frac{x_1}{x_2} \in [0, 1], \qquad \mu = \frac{y_1}{y_2} \in [0, 1], \qquad
  h_U = z_1 - \lambda z_2, \qquad h_V = w_1 - \mu w_2.
\]
Again by Lemma~\ref{lem:r3-indep}, $h_U \neq 0$ (else $u(1) = \lambda u(2)$) and $h_V \neq 0$ (else $v(1) = \mu v(2)$). Applying the invertible shear-and-scale transformation
\[
  T(x, y, z) = \left(\frac{x}{x_2},\; \frac{y}{y_2},\; \frac{z - (z_2/x_2) x - (w_2/y_2) y}{h_U}\right)
\]
maps $C$ to a convex set $C' = T(C)$ and maps $u, v$ to
\[
  u^*(0) = (0, 0, 0), \quad u^*(1) = (\lambda, 0, 1), \quad u^*(2) = (1, 0, 0),
\]
\[
  v^*(0) = (0, 0, 0), \quad v^*(1) = (0, \mu, r), \quad v^*(2) = (0, 1, 0),
\]
where $r = h_V / h_U \neq 0$ and $\lambda, \mu \in [0, 1]$.

We now use Lemma~\ref{lem:r3-convpos} to eliminate $r < 0$ and all boundary values $\lambda, \mu \in \{0, 1\}$:
\begin{itemize}
  \item \emph{Case $r < 0$.} Write $\rho = -r > 0$. Then the four nonnegative weights $\frac{\rho(1-\lambda)}{1+\rho}$, $\frac{\rho\lambda}{1+\rho}$, $\frac{1-\mu}{1+\rho}$, $\frac{\mu}{1+\rho}$ sum to $1$ and satisfy
  \[
    \frac{\rho(1-\lambda)}{1+\rho} p(0, 1) + \frac{\rho\lambda}{1+\rho} p(2, 1)
    + \frac{1-\mu}{1+\rho} p(1, 0) + \frac{\mu}{1+\rho} p(1, 2)
    = (\lambda, \mu, 1 - \rho) = p(1, 1),
  \]
  contradicting Lemma~\ref{lem:r3-convpos}. Hence $r > 0$; set $\rho = r > 0$.
  \item \emph{Case $\lambda = 0$.} Then $p(0, 1) = (0, \mu, \rho)$ satisfies
  \[
    \frac{1 - \mu}{1 + \rho} p(0, 0) + \frac{\mu}{1 + \rho} p(0, 2) + \frac{\rho}{1 + \rho} p(1, 1)
    = \left(0, \mu, \frac{\rho(1+\rho)}{1+\rho}\right) = p(0, 1),
  \]
  contradicting Lemma~\ref{lem:r3-convpos}.
  \item \emph{Case $\lambda = 1$.} Identically, $p(2, 1) = \frac{1-\mu}{1+\rho} p(2, 0) + \frac{\mu}{1+\rho} p(2, 2) + \frac{\rho}{1+\rho} p(1, 1)$, contradiction.
  \item \emph{Case $\mu = 0$.} Then $p(1, 0) = \frac{\rho(1-\lambda)}{1+\rho} p(0, 0) + \frac{\rho\lambda}{1+\rho} p(2, 0) + \frac{1}{1+\rho} p(1, 1)$, contradiction.
  \item \emph{Case $\mu = 1$.} Then $p(1, 2) = \frac{\rho(1-\lambda)}{1+\rho} p(0, 2) + \frac{\rho\lambda}{1+\rho} p(2, 2) + \frac{1}{1+\rho} p(1, 1)$, contradiction.
\end{itemize}
Therefore $\lambda, \mu \in (0, 1)$ and $\rho > 0$.
\end{proof}

\subsection{Vertical bracketing and the two-subset contradiction}

The final step rules out the three-parameter normal form using just two $7$-element subsets and the following elementary observation.

\begin{lemma}[Vertical bracketing]\label{lem:r3-bracket}
Let $C \subseteq \R^3$ be convex, and suppose $(x, y, z_{\mathrm{lo}}) \in C$, $(x, y, z_{\mathrm{hi}}) \in C$, and $(x, y, z_{\mathrm{mid}}) \notin C$. If $z_{\mathrm{lo}} < z_{\mathrm{mid}}$, then $z_{\mathrm{hi}} < z_{\mathrm{mid}}$.
\end{lemma}
\begin{proof}
If $z_{\mathrm{hi}} \ge z_{\mathrm{mid}}$, then $(x, y, z_{\mathrm{mid}})$ lies on the vertical segment between $(x, y, z_{\mathrm{lo}})$ and $(x, y, z_{\mathrm{hi}})$, hence belongs to $C$ by convexity, contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r3}]
Suppose toward a contradiction that a convex set $C \subseteq \R^3$ additively $2$-shatters a $3 \times 3$ grid. By Proposition~\ref{prop:r3-normal}, there exist a convex set $C' \subseteq \R^3$, parameters $\lambda, \mu \in (0, 1)$ and $\rho > 0$, and translates $y : \mathcal{P}(\{0, 1, 2\}^2) \to \R^3$ such that $y(S) + u^*(a) + v^*(b) \in C' \iff (a, b) \in S$.

Consider the two $7$-element subsets
\[
  S_1 = \{0, 1, 2\}^2 \setminus \{(1, 0), (1, 2)\}, \qquad
  S_2 = \{0, 1, 2\}^2 \setminus \{(0, 1), (2, 1)\},
\]
and let $y(S_2) - y(S_1) = (d_x, d_y, d_z)$. Notice that $S_1$ and $S_2$ are each invariant under swapping indices $0 \leftrightarrow 2$ in the first coordinate (which reflects $x \mapsto 1 - x$ and replaces $\lambda$ by $1 - \lambda \in (0, 1)$) and under swapping $0 \leftrightarrow 2$ in the second coordinate (which reflects $y \mapsto 1 - y$ and replaces $\mu$ by $1 - \mu \in (0, 1)$). Translating $C'$ by $-y(S_1)$ and applying reflections $(x, y, z) \mapsto (s_x x + o_x, s_y y + o_y, z)$ with $s_x, s_y \in \{\pm 1\}$ and $o_x, o_y \in \{0, 1\}$ chosen so that $a = s_x d_x \ge 0$ and $b = s_y d_y \ge 0$ (and setting $c = d_z$), we obtain a convex set $\widetilde{C} \subseteq \R^3$ and parameters $\lambda, \mu \in (0, 1)$, $\rho > 0$, $a \ge 0$, $b \ge 0$, $c \in \R$ containing the eight points
\begin{align*}
  A_{02} &= (0, 1, 0), & A_{22} &= (1, 1, 0), & A_{01} &= (0, \mu, \rho), & A_{11} &= (\lambda, \mu, 1 + \rho), \\
  B_{00} &= (a, b, c), & B_{02} &= (a, b + 1, c), & B_{11} &= (a + \lambda, b + \mu, c + 1 + \rho), & B_{12} &= (a + \lambda, b + 1, c + 1),
\end{align*}
corresponding to $(0, 2), (2, 2), (0, 1), (1, 1) \in S_1$ and $(0, 0), (0, 2), (1, 1), (1, 2) \in S_2$, while omitting the two points
\[
  P_{\mathrm{top}} = (\lambda, 1, 1) \notin \widetilde{C} \quad (\text{from }(1, 2) \notin S_1), \qquad
  Q_{\mathrm{left}} = (a, b + \mu, c + \rho) \notin \widetilde{C} \quad (\text{from }(0, 1) \notin S_2).
\]
By convexity, $\widetilde{C}$ also contains the base points directly below $Q_{\mathrm{left}}$ and $P_{\mathrm{top}}$:
\[
  Y_1 = (1 - \mu) B_{00} + \mu B_{02} = (a, b + \mu, c) \in \widetilde{C}, \qquad
  Y_2 = (1 - \lambda) A_{02} + \lambda A_{22} = (\lambda, 1, 0) \in \widetilde{C},
\]
which satisfy $c < c + \rho$ and $0 < 1$. We now analyze three exhaustive cases for $(a, b) \in [0, \infty)^2$:

\medskip
\noindent\textbf{Case 1: $b \le 1 - \mu$.}
Set $t = b / (1 - \mu) \in [0, 1]$ and note $a + \lambda > 0$. By convexity of $\widetilde{C}$,
\begin{align*}
  X_1 &= \frac{\lambda(1 - t)}{a + \lambda} A_{01} + \frac{\lambda t}{a + \lambda} A_{02} + \frac{a}{a + \lambda} B_{11}
       = \left(a,\; b + \mu,\; \frac{\lambda(1 - t)\rho + a(c + 1 + \rho)}{a + \lambda}\right) \in \widetilde{C}, \\
  X_2 &= \frac{a}{a + \lambda} A_{02} + \frac{\lambda t}{a + \lambda} B_{11} + \frac{\lambda(1 - t)}{a + \lambda} B_{12}
       = \left(\lambda,\; 1,\; \frac{\lambda(c + 1 + t\rho)}{a + \lambda}\right) \in \widetilde{C}.
\end{align*}
Applying Lemma~\ref{lem:r3-bracket} to $(Y_1, X_1, Q_{\mathrm{left}})$ and $(Y_2, X_2, P_{\mathrm{top}})$ yields
\[
  \lambda(1 - t)\rho + a(c + 1 + \rho) < (a + \lambda)(c + \rho)
  \quad\text{and}\quad
  \lambda(c + 1 + t\rho) < a + \lambda.
\]
Simplifying gives $a < \lambda c + \lambda t \rho$ and $\lambda c + \lambda t \rho < a$, a contradiction.

\medskip
\noindent\textbf{Case 2: $b > 1 - \mu$ and $a \le \lambda$.}
Set $s = a / \lambda \in [0, 1]$ and note $b + 1 - \mu > 0$. Using the algebraic identity $(1 - \mu)\mu + b(b + 1) = (b + \mu)(b + 1 - \mu)$, convexity of $\widetilde{C}$ yields
\begin{align*}
  X_1' &= \frac{(1 - \mu)(1 - s)}{b + 1 - \mu} A_{01} + \frac{(1 - \mu)s}{b + 1 - \mu} A_{11} + \frac{b}{b + 1 - \mu} B_{02}
        = \left(a,\; b + \mu,\; \frac{(1 - \mu)(\rho + s) + b c}{b + 1 - \mu}\right) \in \widetilde{C}, \\
  X_2' &= \frac{b}{b + 1 - \mu} A_{11} + \frac{(1 - \mu)(1 - s)}{b + 1 - \mu} B_{12} + \frac{(1 - \mu)s}{b + 1 - \mu} B_{02}
        = \left(\lambda,\; 1,\; \frac{b(1 + \rho) + (1 - \mu)(c + 1 - s)}{b + 1 - \mu}\right) \in \widetilde{C}.
\end{align*}
Applying Lemma~\ref{lem:r3-bracket} to $(Y_1, X_1', Q_{\mathrm{left}})$ and $(Y_2, X_2', P_{\mathrm{top}})$ yields
\[
  (1 - \mu)(\rho + s) + bc < (b + 1 - \mu)(c + \rho)
  \quad\text{and}\quad
  b(1 + \rho) + (1 - \mu)(c + 1 - s) < b + 1 - \mu.
\]
Simplifying gives $(1 - \mu)s < (1 - \mu)c + b\rho$ and $(1 - \mu)c + b\rho < (1 - \mu)s$, a contradiction.

\medskip
\noindent\textbf{Case 3: $b > 1 - \mu$ and $a > \lambda$.}
Write $\delta_x = a - \lambda > 0$, $\delta_y = b - (1 - \mu) > 0$, and $W = 2 + \frac{\delta_x}{\lambda} + \frac{\delta_y}{1 - \mu} > 2$. By convexity of $\widetilde{C}$,
\begin{align*}
  X_3 &= \frac{1 + \delta_x/\lambda}{W} A_{02} + \frac{\delta_y/(1 - \mu)}{W} A_{11} + \frac{1}{W} B_{11}
       = \left(\lambda,\; 1,\; \frac{(\delta_y/(1 - \mu))(1 + \rho) + (c + 1 + \rho)}{W}\right) \in \widetilde{C}, \\
  X_4 &= \frac{\delta_x/\lambda}{W} B_{11} + \frac{1 + \delta_y/(1 - \mu)}{W} B_{02} + \frac{1}{W} A_{11}
       = \left(a,\; b + \mu,\; \frac{(\delta_x/\lambda)(c + 1 + \rho) + (1 + \delta_y/(1 - \mu))c + (1 + \rho)}{W}\right) \in \widetilde{C}.
\end{align*}
(To verify the first two coordinates of $X_3$ and $X_4$: for $X_3$, the $x$-numerator is $(\delta_y/(1-\mu))\lambda + (a + \lambda) = \lambda W$ and the $y$-numerator is $1 + \delta_x/\lambda + (\delta_y/(1-\mu))\mu + (b + \mu) = 2 + \delta_x/\lambda + \delta_y/(1-\mu) = W$; for $X_4$, the $x$-numerator is $(\delta_x/\lambda)(a + \lambda) + (1 + \delta_y/(1-\mu))a + \lambda = a W$ and the $y$-numerator is $(\delta_x/\lambda)(b + \mu) + (1 + \delta_y/(1-\mu))(b + 1) + \mu = (b + \mu) W$.)

Applying Lemma~\ref{lem:r3-bracket} to $(Y_2, X_3, P_{\mathrm{top}})$ and $(Y_1, X_4, Q_{\mathrm{left}})$ yields
\begin{align*}
  \frac{\delta_y}{1 - \mu}(1 + \rho) + c + 1 + \rho &< 2 + \frac{\delta_x}{\lambda} + \frac{\delta_y}{1 - \mu}, \\
  \frac{\delta_x}{\lambda}(c + 1 + \rho) + \left(1 + \frac{\delta_y}{1 - \mu}\right)c + 1 + \rho &< \left(2 + \frac{\delta_x}{\lambda} + \frac{\delta_y}{1 - \mu}\right)(c + \rho).
\end{align*}
Canceling common terms gives $\frac{\delta_y}{1 - \mu}\rho + c + \rho < 1 + \frac{\delta_x}{\lambda}$ and $1 + \frac{\delta_x}{\lambda} < \frac{\delta_y}{1 - \mu}\rho + c + \rho$, a contradiction.
\end{proof}

\section{Hyperplane Avoidance and Sign-Vector Arrangement Bounds}\label{sec:arrangements}

We now turn to the general-dimension bound of Theorem~\ref{thm:exp}. Throughout Sections~\ref{sec:arrangements}--\ref{sec:master}, $\ip{u}{v} = \sum_{k=1}^D u_k v_k$ denotes the standard inner product on $\R^D$. We begin with two elementary linear-algebraic lemmas: moment-curve hyperplane avoidance and an inductive Zaslavsky-type sign-vector bound \cite{Zaslavsky1975}.

\begin{lemma}[Polynomial moment-curve hyperplane avoidance]\label{lem:avoid}
Let $D \ge 0$, let $L$ be a finite set of pairs $(a, \beta) \in \R^D \times \R$ with $a \neq 0$, and let $\eta > 0$. Then there exists $v \in (-\eta, \eta)^D$ such that $\ip{a}{v} \neq \beta$ for all $(a, \beta) \in L$. In particular, for any finite set $W \subseteq \R^D \setminus \{0\}$, there exists $\varphi \in \R^D$ with $\ip{\varphi}{w} \neq 0$ for all $w \in W$.
\end{lemma}
\begin{proof}
For each $p = (a, \beta) \in L$, consider the polynomial $P_p(t) = \sum_{k=1}^D a_k t^k - \beta \in \R[t]$. Since $a \neq 0$, some coefficient $a_{k_0}$ ($1 \le k_0 \le D$) is nonzero, so the $t^{k_0}$-coefficient of $P_p$ is $a_{k_0} \neq 0$ and $P_p$ is a nonzero polynomial. Therefore the union of the real roots of $\{P_p : p \in L\}$ is finite, whereas the open interval $(0, \min\{1, \eta\})$ is infinite. Choosing $t \in (0, \min\{1, \eta\})$ avoiding all these roots and setting $v = (t, t^2, \dots, t^D)$ gives $|v_k| = t^k \le t < \eta$ and $\ip{a}{v} - \beta = P_p(t) \neq 0$ for all $p \in L$.
\end{proof}

For $x \in \R$, define $\sgn(x) \in \{-1, 0, 1\}$ by $\sgn(x) = 1$ if $x > 0$, $\sgn(x) = -1$ if $x < 0$, and $\sgn(x) = 0$ if $x = 0$. Given a finite set $R \subseteq \R^D$, define the \emph{sign map} $\sigma_R : \R^D \to \{-1, 0, 1\}^R$ by $\sigma_R(v)(r) = \sgn(\ip{r}{v})$.

\begin{theorem}[Sign-vector hyperplane arrangement bound]\label{thm:zaslavsky}
Let $V \subseteq \R^D$ be a linear subspace of dimension $d = \dim V$, and let $R \subseteq \R^D$ be a finite set of size $M = |R|$. Then the image $\{\sigma_R(v) : v \in V\}$ satisfies
\[
  \bigl|\{\sigma_R(v) : v \in V\}\bigr| \le \sum_{j=0}^d 2^j \binom{M}{j} \le (2M + 1)^d.
\]
\end{theorem}
\begin{proof}
The second inequality is immediate from $\binom{M}{j} \le M^j$ and $\binom{d}{j} \ge 1$ for $0 \le j \le d$:
\[
  \sum_{j=0}^d 2^j \binom{M}{j} \le \sum_{j=0}^d \binom{d}{j} (2M)^j = (2M + 1)^d.
\]
We prove the first inequality by induction on $M = |R|$ simultaneously for all subspaces $V$. If $R = \emptyset$, there is only $1 \le 2^0 \binom{0}{0}$ sign vector. For the induction step, write $R' = R \cup \{r\}$ with $r \notin R$, and consider the linear functional $f_r : V \to \R$ defined by $f_r(v) = \ip{r}{v}$. Let $S_1 = \sigma_R(V)$. If $f_r \equiv 0$ on $V$, then $\sigma_{R'}(v)(r) = 0$ for all $v \in V$, so $|\sigma_{R'}(V)| = |S_1| \le \sum_{j=0}^d 2^j \binom{M}{j} \le \sum_{j=0}^d 2^j \binom{M+1}{j}$.

Otherwise $f_r \neq 0$, so $K = \ker(f_r) \subseteq V$ has dimension $d - 1$. Let $S_0 = \sigma_R(K)$ and $S_0' = S_0 \cap S_1 \subseteq S_1$. We claim that for every $g \in S_1 \setminus S_0'$, the value $\sgn(\ip{r}{v})$ is uniquely determined among all $v \in V$ with $\sigma_R(v) = g$. Indeed, suppose $v, w \in V$ satisfy $\sigma_R(v) = \sigma_R(w) = g$ with $\sgn(\ip{r}{v}) \neq \sgn(\ip{r}{w})$. If either $\ip{r}{v} = 0$ or $\ip{r}{w} = 0$, then $g \in \sigma_R(K) = S_0$, contradicting $g \notin S_0'$. Otherwise $\ip{r}{v}$ and $\ip{r}{w}$ have opposite nonzero signs; say $\ip{r}{w} < 0 < \ip{r}{v}$. Then $v_0 = \ip{r}{v} w + (-\ip{r}{w}) v \in V$ satisfies $\ip{r}{v_0} = 0$ (so $v_0 \in K$) and, since both coefficients are strictly positive, $\sgn(\ip{x}{v_0}) = \sgn(\ip{x}{v}) = g(x)$ for every $x \in R$, again contradicting $g \notin S_0'$.

Consequently, each $g \in S_1 \setminus S_0'$ extends to at most $1$ sign pattern on $R'$, while each $g \in S_0'$ extends to at most $3$ sign patterns ($\pm 1, 0$). Therefore
\[
  |\sigma_{R'}(V)| \le |S_1 \setminus S_0'| + 3 |S_0'| = |S_1| + 2 |S_0'| \le |S_1| + 2 |S_0|.
\]
By the induction hypothesis applied to $(V, R)$ and $(K, R)$ and Pascal's identity,
\[
  |\sigma_{R'}(V)| \le \sum_{j=0}^d 2^j \binom{M}{j} + 2 \sum_{j=0}^{d-1} 2^j \binom{M}{j}
  = 1 + \sum_{k=0}^{d-1} 2^{k+1}\left(\binom{M}{k+1} + \binom{M}{k}\right)
  = \sum_{j=0}^d 2^j \binom{M + 1}{j}. \qedhere
\]
\end{proof}

\section{Seidel's Upper Bound Theorem and Minkowski-Sum Strict Vertices}\label{sec:minkowski}

To control the size of the projected dual intersection $I^-(v) \cap I^+(v)$ in $v^\perp \simeq \R^n$, we need an explicit single-exponential upper bound on the number of strict extreme tuples of an $n$-summand Minkowski sum in $\R^r$ ($r \le n$). While sharp $f$-vector bounds for Minkowski sums are known via relative Stanley--Reisner theory (Adiprasito--Sanyal \cite{AdiprasitoSanyal2016}; see also Fukuda--Weibel \cite{FukudaWeibel2007}), we present here a short, completely self-contained proof via Seidel's elementary orientation proof of the Upper Bound Theorem \cite{Seidel1995} (cf.\ McMullen \cite{McMullen1970}) applied to a generically perturbed Cayley-dual simple polytope.

\subsection{Bounded simple polytopes via Seidel's orientation argument}

Let $A_1, \dots, A_N \in \R^D$ and $b_1, \dots, b_N \in \R$ define a polyhedron
\[
  P = \bigl\{x \in \R^D : \ip{A_a}{x} \le b_a \text{ for all } a \in [N]\bigr\},
\]
where $[N] = \{1, \dots, N\}$. For $x \in P$, let $T(x) = \{a \in [N] : \ip{A_a}{x} = b_a\}$ denote its set of tight constraints. We call $P$ \emph{bounded} if there exists $R > 0$ with $\|x\|_\infty \le R$ for all $x \in P$, and \emph{simple} if $|T(x)| \le D$ for every $x \in P$. A point $x \in P$ is a \emph{basis vertex} if $|T(x)| = D$ and $\{A_a : a \in T(x)\}$ is linearly independent.

\begin{theorem}[Simple polytope face and vertex bound]\label{thm:seidel}
Let $P = \{x \in \R^D : \forall a \in [N],\; \ip{A_a}{x} \le b_a\}$ be a bounded simple polytope in $\R^D$, and let $\mathcal{V} = \{T(x) : x \text{ is a basis vertex of } P\}$. Then:
\begin{enumerate}
  \item Every $S \in \mathcal{V}$ satisfies $|S| = D$, and
  \[
    |\mathcal{V}| \le 2 \sum_{j=0}^{\lfloor D/2 \rfloor} \binom{N}{j}.
  \]
  \item For every subset $E \subseteq [N]$ such that the face $F(E) = \{x \in P : \forall a \in E,\; \ip{A_a}{x} = b_a\}$ is nonempty, there exists $S \in \mathcal{V}$ with $E \subseteq S$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\mathcal{B} = \{S \subseteq [N] : |S| = D \text{ and } \{A_a : a \in S\} \text{ is linearly independent}\}$. For each $S \in \mathcal{B}$, $\{A_a : a \in S\}$ is a basis of $\R^D$, so there exists a unique \emph{negative dual basis} $\{d_S(a) : a \in S\} \subseteq \R^D \setminus \{0\}$ satisfying $\ip{A_b}{d_S(a)} = -\delta_{ab}$ for all $a, b \in S$. Consequently, every $v \in \R^D$ expands as
\begin{equation}\label{eq:dual-expand}
  v = \sum_{a \in S} \bigl(-\ip{A_a}{v}\bigr)\, d_S(a).
\end{equation}
By Lemma~\ref{lem:avoid}, choose a generic linear functional $\varphi \in \R^D$ such that $\ip{\varphi}{d_S(a)} \neq 0$ for all $S \in \mathcal{B}$ and all $a \in S$.

\medskip
\noindent\emph{Proof of (1).} For each $S \in \mathcal{V}$, pick a basis vertex $x(S) \in P$ with $T(x(S)) = S$ (in fact $x(S)$ is unique), and partition $S = S^+ \sqcup S^-$ where
\[
  S^+ = \bigl\{a \in S : \ip{\varphi}{d_S(a)} > 0\bigr\}, \qquad
  S^- = \bigl\{a \in S : \ip{\varphi}{d_S(a)} < 0\bigr\}.
\]
Since $\ip{\varphi}{d_S(a)} \neq 0$ for all $a \in S$, we have $|S^+| + |S^-| = D$.

We claim that $x(S)$ is the \emph{unique} maximizer of $\ip{\varphi}{\cdot}$ on $F(S^+)$. Indeed, let $z \in F(S^+)$ with $z \neq x(S)$. Applying \eqref{eq:dual-expand} to $v = z - x(S)$ gives
\[
  \ip{\varphi}{z} - \ip{\varphi}{x(S)} = \sum_{a \in S} \bigl(-\ip{A_a}{z - x(S)}\bigr)\,\ip{\varphi}{d_S(a)}.
\]
For every $a \in S$, we have $\ip{A_a}{x(S)} = b_a \ge \ip{A_a}{z}$, so $-\ip{A_a}{z - x(S)} \ge 0$; for $a \in S^+$, equality holds since $z \in F(S^+)$, so the $a$-term vanishes; and for $a \in S^-$, $\ip{\varphi}{d_S(a)} < 0$, so the $a$-term is nonpositive. Since $z \neq x(S)$, at least one coefficient $-\ip{A_a}{z - x(S)}$ is strictly positive, necessarily with $a \in S^-$, whence $\ip{\varphi}{z} < \ip{\varphi}{x(S)}$. By the symmetric argument, $x(S)$ is the unique minimizer of $\ip{\varphi}{\cdot}$ on $F(S^-)$.

Now split $\mathcal{V} = \mathcal{V}_1 \cup \mathcal{V}_2$, where $\mathcal{V}_1 = \{S \in \mathcal{V} : |S^+| \le \lfloor D/2 \rfloor\}$ and $\mathcal{V}_2 = \{S \in \mathcal{V} : |S^-| \le \lfloor D/2 \rfloor\}$ (which cover $\mathcal{V}$ because $|S^+| + |S^-| = D$). The map $S \mapsto S^+$ is injective on $\mathcal{V}_1$: if $S_1^+ = S_2^+$, then $x(S_2) \in F(S_1^+)$ and $x(S_1) \in F(S_2^+)$, so if $x(S_1) \neq x(S_2)$ we obtain $\ip{\varphi}{x(S_2)} < \ip{\varphi}{x(S_1)} < \ip{\varphi}{x(S_2)}$, impossible; thus $x(S_1) = x(S_2)$ and $S_1 = T(x(S_1)) = T(x(S_2)) = S_2$. Symmetrically, $S \mapsto S^-$ is injective on $\mathcal{V}_2$. Since both maps take values in $\{T \subseteq [N] : |T| \le \lfloor D/2 \rfloor\}$, we conclude
\[
  |\mathcal{V}| \le |\mathcal{V}_1| + |\mathcal{V}_2| \le 2 \sum_{j=0}^{\lfloor D/2 \rfloor} \binom{N}{j}.
\]

\medskip
\noindent\emph{Proof of (2).} Let $E \subseteq [N]$ have $F(E) \neq \emptyset$. Choose $w \in F(E)$ maximizing $|T(w)|$ (which is bounded by $N$). We claim that $U = \vspan\{A_a : a \in T(w)\} = \R^D$. Otherwise there exists a nonzero vector $h \in \R^D$ orthogonal to $U$, so $\ip{A_a}{h} = 0$ for all $a \in T(w)$. Because $P$ is bounded, the ray $\{w + t h : t \ge 0\}$ cannot stay inside $P$, so the set $I_+ = \{a \in [N] : \ip{A_a}{h} > 0\}$ is nonempty. Let
\[
  t^* = \min_{a \in I_+} \frac{b_a - \ip{A_a}{w}}{\ip{A_a}{h}},
\]
attained at some $a^* \in I_+$. Since $a^* \notin T(w)$ (as $\ip{A_{a^*}}{h} > 0$), we have $t^* > 0$, and $w' = w + t^* h$ satisfies $w' \in P$, $T(w) \subseteq T(w')$ (in particular $E \subseteq T(w')$, so $w' \in F(E)$), and $a^* \in T(w') \setminus T(w)$, contradicting the maximality of $|T(w)|$.

Thus $\vspan\{A_a : a \in T(w)\} = \R^D$, which forces $|T(w)| \ge D$. Because $P$ is simple, $|T(w)| \le D$, so $|T(w)| = D$ and $\{A_a : a \in T(w)\}$ is linearly independent. Hence $w$ is a basis vertex with $E \subseteq T(w) \in \mathcal{V}$.
\end{proof}

\subsection{Minkowski-sum strict extreme vertices in $\R^r$ ($r \le n$)}

For $n \ge 1$, $m \ge 2$, $r \ge 0$, and $Q = (Q_1, \dots, Q_n)$ where each $Q_k : [m] \to \R^r$, we say a grid tuple $i = (i_1, \dots, i_n) \in [m]^n$ is a \emph{strict extreme tuple} of $Q$, written $i \in \SV(Q)$, if there exists $u \in \R^r$ such that
\[
  \ip{u}{Q_k(j)} < \ip{u}{Q_k(i_k)} \qquad \text{for all } k \in [n] \text{ and all } j \in [m] \setminus \{i_k\}.
\]
Equivalently, $\sum_{k=1}^n Q_k(i_k)$ is the unique maximizer of $\ip{u}{\cdot}$ over the Minkowski sum $Q_1 + \dots + Q_n$ with a unique representation $(i_1, \dots, i_n)$.

We first note a quick binomial tail estimate.

\begin{lemma}[Binomial tail bound]\label{lem:binom-tail}
For all integers $n \ge 0$ and $m \ge 1$,
\[
  \sum_{j=0}^{n-1} \binom{nm}{j} \le 3^n m^{n-1}.
\]
\end{lemma}
\begin{proof}
The case $n = 0$ is trivial. For $n \ge 1$, since $1/m \le 1$, we have $(1/m)^{n-1} \le (1/m)^j$ for all $0 \le j \le n - 1$, hence
\[
  m^{-(n-1)} \sum_{j=0}^{n-1} \binom{nm}{j}
  \le \sum_{j=0}^{n-1} \binom{nm}{j} m^{-j}
  \le \left(1 + \frac{1}{m}\right)^{nm}
  = \left(\left(1 + \frac{1}{m}\right)^m\right)^n
  \le e^n \le 3^n.
\]
Multiplying both sides by $m^{n-1}$ completes the proof.
\end{proof}

\begin{theorem}[Minkowski-sum vertex bound]\label{thm:minkowski}
Let $n \ge 1$, $m \ge 2$, and $r \le n$. For any $Q_1, \dots, Q_n : [m] \to \R^r$,
\[
  |\SV(Q)| \le 12^n m^{n-1}.
\]
\end{theorem}
\begin{proof}
\emph{Step 1: Centering and span reduction.} Replace each $Q_k(j)$ by $Q_k^c(j) = Q_k(j) - \frac{1}{m}\sum_{j'=1}^m Q_k(j')$; this preserves $\SV(Q)$ and ensures $\sum_{j=1}^m Q_k^c(j) = 0$ for all $k$. Let $W = \vspan\{Q_k^c(j) : k \in [n],\; j \in [m]\} \subseteq \R^r$ and $r' = \dim W \le r \le n$. If $r' = 0$, then $Q^c \equiv 0$, so $\SV(Q) = \emptyset$ (as $m \ge 2$) and the bound is trivial. Thus assume $r' \ge 1$. Fixing a basis of $W$ transports $Q^c$ to $q_1, \dots, q_n : [m] \to \R^{r'}$ with $\sum_{j=1}^m q_k(j) = 0$, $\vspan\{q_k(j)\} = \R^{r'}$, and $\SV(Q) \subseteq \SV(q)$ (by restricting separating functionals to $W$).

\medskip
\noindent\emph{Step 2: Coercivity of the support-function sum.} Define $f : \R^{r'} \to \R$ by $f(u) = \sum_{k=1}^n \max_{j \in [m]} \ip{u}{q_k(j)}$. For each $u \neq 0$ and each $k$, since $\sum_j \ip{u}{q_k(j)} = 0$, we have $\max_j \ip{u}{q_k(j)} \ge 0$; moreover, if every $k$ had $\max_j \ip{u}{q_k(j)} = 0$, then $\ip{u}{q_k(j)} = 0$ for all $k, j$, contradicting $\vspan\{q_k(j)\} = \R^{r'}$. Hence $f(u) > 0$ on the compact unit $\ell_\infty$-sphere $S_\infty = \{u \in \R^{r'} : \|u\|_\infty = 1\}$. By continuity, $\delta = \min_{u \in S_\infty} f(u) > 0$, and by positive homogeneity,
\begin{equation}\label{eq:coercive}
  \delta \|u\|_\infty \le f(u) \qquad \text{for all } u \in \R^{r'}.
\end{equation}

\medskip
\noindent\emph{Step 3: Cayley-dual polytope.} Let $D = r' + (n - 1) \le 2n - 1$ and $N = nm$, and index $[N]$ by $[n] \times [m]$. Write a vector $x \in \R^D$ as $x = (u, \alpha)$ with $u \in \R^{r'}$ and $\alpha = (\alpha_1, \dots, \alpha_{n-1}) \in \R^{n-1}$, and set $\alpha_n = 1 - \sum_{k=1}^{n-1} \alpha_k$ (with the empty sum $0$ when $n = 1$). Define the $N$ linear inequalities
\[
  \ip{A_{k, j}}{x} := \ip{q_k(j)}{u} - \alpha_k \le 0 \quad (1 \le k \le n - 1), \qquad
  \ip{A_{n, j}}{x} := \ip{q_n(j)}{u} + \sum_{k=1}^{n-1} \alpha_k \le 1 \quad (k = n),
\]
so $b_{k, j} = 0$ for $k < n$ and $b_{n, j} = 1$. Equivalently, $\ip{q_k(j)}{u} \le \alpha_k$ for all $k \in [n]$ and $j \in [m]$ (with $\sum_{k=1}^n \alpha_k = 1$).

For any perturbation $\varepsilon \in \R^N$ with $\|\varepsilon\|_\infty < \frac{1}{2n}$, the perturbed polytope $P_\varepsilon = \{x \in \R^D : \forall a \in [N],\; \ip{A_a}{x} \le b_a + \varepsilon_a\}$ is bounded: every $x = (u, \alpha) \in P_\varepsilon$ satisfies $\max_j \ip{q_k(j)}{u} \le \alpha_k + \frac{1}{2n}$ for all $k$, so summing over $k$ yields $f(u) \le 1 + \frac{1}{2} \le 2$, whence $\|u\|_\infty \le 2/\delta$ by \eqref{eq:coercive}; substituting this bound back into $\ip{q_k(1)}{u} - 1 \le \alpha_k$ ($k < n$) and $\sum_{k=1}^{n-1} \alpha_k \le 2 - \ip{q_n(1)}{u}$ uniformly bounds every $|\alpha_k|$.

\medskip
\noindent\emph{Step 4: Witnesses and right-inverses for every $i \in \SV(Q)$.} Let $i \in \SV(Q) \subseteq \SV(q)$, and let $u_0 \in \R^{r'}$ witness $i \in \SV(q)$. Because $\sum_j \ip{u_0}{q_k(j)} = 0$ and $m \ge 2$, each $\ip{u_0}{q_k(i_k)}$ is strictly positive, so $S_u = \sum_{k=1}^n \ip{u_0}{q_k(i_k)} > 0$. Setting $u_1 = S_u^{-1} u_0$ and $\alpha_1(k) = \ip{u_1}{q_k(i_k)}$ ($1 \le k \le n - 1$) yields $\xi_i = (u_1, \alpha_1) \in \R^D$ such that
\[
  \ip{A_{k, i_k}}{\xi_i} = b_{k, i_k} \quad (\forall k \in [n]), \qquad
  \ip{A_{k, j}}{\xi_i} + \delta_i \le b_{k, j} \quad (\forall k \in [n],\; j \neq i_k)
\]
for some $\delta_i > 0$. Moreover, the $n$ constraint normals $\{A_{k, i_k} : k \in [n]\}$ are linearly independent: if $\sum_{k=1}^n c_k A_{k, i_k} = 0$, looking at the last $n - 1$ coordinates gives $-c_k + c_n = 0$ for $k < n$, so $c_1 = \dots = c_n$; taking the inner product with $\xi_i$ then gives $0 = \sum_{k=1}^n c_k b_{k, i_k} = c_n$. Hence the linear evaluation map $x \mapsto (\ip{A_{k, i_k}}{x})_{k=1}^n$ is surjective from $\R^D$ onto $\R^n$ and admits a linear right inverse $L_i : \R^n \to \R^D$ satisfying $\ip{A_{k, i_k}}{L_i(v)} = v_k$ for all $v \in \R^n$ and $k \in [n]$.

\medskip
\noindent\emph{Step 5: Generic RHS perturbation and Seidel counting.} For every $(D + 1)$-element subset $T \subseteq [N]$, the $D + 1$ vectors $\{A_a : a \in T\} \subseteq \R^D$ are linearly dependent, so there exists a nonzero $\psi_T \in \R^N$ supported on $T$ with $\sum_{a \in [N]} \psi_T(a) A_a = 0$. Set
\[
  C_{\mathrm{norm}} = 1 + \max_{i \in \SV(Q)} \sum_{k=1}^n \sum_{j=1}^m \sum_{\ell=1}^n \bigl|\ip{A_{k, j}}{L_i(e_\ell)}\bigr|, \qquad
  \delta_{\min} = \min_{i \in \SV(Q)} \delta_i > 0,
\]
(with $C_{\mathrm{norm}} = 1$, $\delta_{\min} = 1$ if $\SV(Q) = \emptyset$), and $\eta = \min\bigl\{\frac{1}{2n},\; \frac{\delta_{\min}}{2 C_{\mathrm{norm}}}\bigr\} > 0$. By Lemma~\ref{lem:avoid}, pick $\varepsilon \in (-\eta, \eta)^N$ avoiding the finite family of hyperplanes $\ip{\psi_T}{\varepsilon} = -\ip{\psi_T}{b}$ over all $T \in \binom{[N]}{D+1}$.

Then $P_\varepsilon$ is bounded (since $\|\varepsilon\|_\infty < \frac{1}{2n}$) and simple: if some $x \in P_\varepsilon$ satisfied $\ip{A_a}{x} = b_a + \varepsilon_a$ for a $(D + 1)$-subset $T$, dotting $\sum_a \psi_T(a) A_a = 0$ with $x$ would yield $\ip{\psi_T}{b} + \ip{\psi_T}{\varepsilon} = 0$, contradicting the choice of $\varepsilon$. Furthermore, for every $i \in \SV(Q)$, defining $v_i \in \R^n$ by $v_i(k) = \varepsilon_{k, i_k}$ and $x_i = \xi_i + L_i(v_i)$, we have
\[
  \ip{A_{k, i_k}}{x_i} = b_{k, i_k} + \varepsilon_{k, i_k} \qquad (\forall k \in [n]),
\]
while for $j \neq i_k$, $|\ip{A_{k, j}}{L_i(v_i)}| \le (C_{\mathrm{norm}} - 1)\eta$ and $|\varepsilon_{k, j}| < \eta$, so
\[
  \ip{A_{k, j}}{x_i} \le b_{k, j} - \delta_i + (C_{\mathrm{norm}} - 1)\eta < b_{k, j} - \delta_{\min} + C_{\mathrm{norm}} \eta + \varepsilon_{k, j} \le b_{k, j} + \varepsilon_{k, j}.
\]
Thus $x_i \in P_\varepsilon$ witnesses that the face $F(E_i)$ for $E_i = \{(k, i_k) : k \in [n]\}$ is nonempty.

Applying Theorem~\ref{thm:seidel} to $P_\varepsilon$ yields a family $\mathcal{V}$ of $D$-element subsets of $[N]$ with $|\mathcal{V}| \le 2 \sum_{j=0}^{\lfloor D/2 \rfloor} \binom{nm}{j}$ such that every $E_i$ ($i \in \SV(Q)$) is contained in some $S \in \mathcal{V}$. Since $i \mapsto E_i$ is injective and $|E_i| = n$, each $S \in \mathcal{V}$ contains at most $\binom{D}{n} \le 2^D \le 2^{2n - 1}$ sets $E_i$. Since $\lfloor D/2 \rfloor \le n - 1$, Lemma~\ref{lem:binom-tail} gives
\[
  |\SV(Q)| \le |\mathcal{V}| \cdot 2^{2n - 1}
  \le 2 \cdot 2^{2n - 1} \sum_{j=0}^{n-1} \binom{nm}{j}
  \le 4^n \cdot 3^n m^{n-1} = 12^n m^{n-1}. \qedhere
\]
\end{proof}

\section{Balanced Alternating Partitions and Deterministic Clarkson--Shor}\label{sec:clarkson}

We now construct balanced partitions $E_k \sqcup O_k$ of each factor $[m]$ that prevent deep monochromatic cones, and we lift Theorem~\ref{thm:minkowski} to $t$-shallow tuples via deterministic Clarkson--Shor subsampling \cite{ClarksonShor1989}.

\subsection{Balanced alternating partitions}

\begin{lemma}[Binomial halving inequality]\label{lem:binom-half}
For all integers $q \ge 0$ and $0 \le t \le q$,
\[
  2^t \binom{2q - t}{q - t} \le \binom{2q}{q}.
\]
\end{lemma}
\begin{proof}
We induct on $t$. The case $t = 0$ is trivial. For $t = k + 1 \le q$, the identity $(2q - k)\binom{2q - k - 1}{q - k - 1} = (q - k)\binom{2q - k}{q - k}$ together with $2(q - k) \le 2q - k$ yields $2\binom{2q - k - 1}{q - k - 1} \le \binom{2q - k}{q - k}$, so multiplying by $2^k$ and applying the induction hypothesis gives $2^{k+1}\binom{2q - (k+1)}{q - (k+1)} \le 2^k \binom{2q - k}{q - k} \le \binom{2q}{q}$.
\end{proof}

\begin{lemma}[Balanced alternating partition]\label{lem:partition}
Let $n \ge 1$, let $m$ be even, and let $t \le m/2$ satisfy $(2 m^2 + 1)^{n+1} < 2^t$. For any map $X : [m] \to \R^{n+1}$, there exists a subset $E \subseteq [m]$ of cardinality $|E| = m/2$ such that for every direction $u \in \R^{n+1}$,
\[
  \bigl|\bigl\{a \in E : \forall b \in [m] \setminus E,\; \ip{u}{X(b)} < \ip{u}{X(a)}\bigr\}\bigr| < t.
\]
\end{lemma}
\begin{proof}
Let $W_X = \{X(a) - X(b) : a, b \in [m]\} \subseteq \R^{n+1}$, so $|W_X| \le m^2$. By Theorem~\ref{thm:zaslavsky} applied to $V = \R^{n+1}$ and $W_X$, the sign map $\sigma_{W_X}(u)$ takes at most $(2 m^2 + 1)^{n+1}$ distinct values as $u$ ranges over $\R^{n+1}$.

For each $u \in \R^{n+1}$, define a strict total order $\prec_u$ on $[m]$ by breaking ties using the index order:
\[
  a \prec_u b \iff \ip{u}{X(a)} < \ip{u}{X(b)} \;\text{ or }\; \bigl(\ip{u}{X(a)} = \ip{u}{X(b)} \text{ and } a < b\bigr).
\]
Let $\mathrm{Top}_t(u) = \{a \in [m] : |\{b \in [m] : a \prec_u b\}| < t\}$ be the $t$ largest elements of $[m]$ under $\prec_u$. Because $\prec_u$ is a strict total order and $t \le m$, we have $|\mathrm{Top}_t(u)| = t$. Moreover, the relation $a \prec_u b$ depends solely on $\sgn(\ip{u}{X(a) - X(b)})$, so the collection $\mathcal{T} = \{\mathrm{Top}_t(u) : u \in \R^{n+1}\}$ satisfies $|\mathcal{T}| \le (2 m^2 + 1)^{n+1}$.

Let $\mathcal{H} = \binom{[m]}{m/2}$ and let $\mathcal{B} = \{E \in \mathcal{H} : \exists T \in \mathcal{T},\; T \subseteq E\}$. Each $T \in \mathcal{T}$ has size $t$, so it is contained in exactly $\binom{m - t}{m/2 - t}$ sets $E \in \mathcal{H}$. By the union bound, Lemma~\ref{lem:binom-half} (with $m = 2q$), and the hypothesis $(2 m^2 + 1)^{n+1} < 2^t$,
\[
  2^t |\mathcal{B}| \le |\mathcal{T}| \cdot 2^t \binom{m - t}{m/2 - t}
  \le |\mathcal{T}| \binom{m}{m/2}
  < 2^t \binom{m}{m/2} = 2^t |\mathcal{H}|,
\]
whence $|\mathcal{B}| < |\mathcal{H}|$. Pick any $E \in \mathcal{H} \setminus \mathcal{B}$. We claim $E$ satisfies the lemma. Suppose toward a contradiction that for some $u \in \R^{n+1}$, the set $S_u = \{a \in E : \forall b \notin E,\; \ip{u}{X(b)} < \ip{u}{X(a)}\}$ has cardinality $|S_u| \ge t$. Then for any $b \notin E$, every $a \in S_u$ satisfies $b \prec_u a$, so $|\{a \in [m] : b \prec_u a\}| \ge |S_u| \ge t$, which implies $b \notin \mathrm{Top}_t(u)$. Thus $\mathrm{Top}_t(u) \subseteq E$, contradicting $E \notin \mathcal{B}$.
\end{proof}

\subsection{Deterministic Clarkson--Shor subsampling for $t$-shallow tuples}

We call a tuple $i \in [m]^n$ \emph{$t$-shallow} for $Q_1, \dots, Q_n : [m] \to \R^n$ if there exists $u \in \R^n$ such that for every $k \in [n]$,
\[
  \bigl|\bigl\{j \in [m] \setminus \{i_k\} : \ip{u}{Q_k(j)} \ge \ip{u}{Q_k(i_k)}\bigr\}\bigr| < t.
\]

\begin{lemma}[Binomial subsampling ratio]\label{lem:clarkson-ratio}
Let $t \ge 2$, $m \ge 4t$, and $s = \lfloor m / (2t) \rfloor$. Then $s \ge 2$ and
\[
  s \binom{m}{s} \le 3 m \binom{m - t}{s - 1}.
\]
\end{lemma}
\begin{proof}
Since $m \ge 4t$, we have $s = \lfloor m/(2t) \rfloor \ge 2$, $2st \le m$, and $s \le m/4$, whence $t + s \le m/2$. Using the identity $s \binom{m}{s} = m \binom{m - 1}{s - 1}$, it suffices to prove $\binom{m - 1}{s - 1} \le 3 \binom{m - t}{s - 1}$, or equivalently $(m - 1)^{\underline{s - 1}} \le 3 (m - t)^{\underline{s - 1}}$ for falling factorials. For every $0 \le j < s - 1$, we have $m - t - j \ge m - t - s \ge m/2$, so $t \le \frac{m}{2s} \le \frac{1}{s}(m - t - j)$, whence
\[
  m - 1 - j \le (m - t - j) + t \le \left(1 + \frac{1}{s}\right)(m - t - j).
\]
Multiplying over $j = 0, \dots, s - 2$ yields
\[
  \frac{(m - 1)^{\underline{s - 1}}}{(m - t)^{\underline{s - 1}}}
  \le \left(1 + \frac{1}{s}\right)^{s - 1}
  \le \left(1 + \frac{1}{s}\right)^s \le e \le 3. \qedhere
\]
\end{proof}

\begin{theorem}[Shallow Minkowski-sum tuple bound]\label{thm:shallow}
Let $n \ge 1$, $t \ge 2$, and $m \ge 4t$. For any $Q_1, \dots, Q_n : [m] \to \R^n$, the set $\mathcal{S}_t(Q) \subseteq [m]^n$ of $t$-shallow tuples satisfies
\[
  |\mathcal{S}_t(Q)| \le 4 t \cdot 36^n m^{n-1}.
\]
\end{theorem}
\begin{proof}
Set $s = \lfloor m / (2t) \rfloor \ge 2$; since $m < (s + 1)(2t) \le 2s(2t) = 4ts$, we have $m \le 4ts$. Let $\mathcal{C} = \binom{[m]}{s}^n$ (so $|\mathcal{C}| = \binom{m}{s}^n$), and consider the incidence set
\[
  \mathcal{G} = \bigl\{(R, i) \in \mathcal{C} \times [m]^n : \forall k,\; i_k \in R_k,\; \text{and } \exists u \in \R^n,\; \forall k,\; \forall j \in R_k \setminus \{i_k\},\; \ip{u}{Q_k(j)} < \ip{u}{Q_k(i_k)}\bigr\}.
\]
We double-count $|\mathcal{G}|$:
\begin{itemize}
  \item \emph{Upper bound by $R \in \mathcal{C}$.} For each fixed $R = (R_1, \dots, R_n) \in \mathcal{C}$, every $i$ with $(R, i) \in \mathcal{G}$ is a strict extreme tuple of the restricted $s$-point families $(Q_k|_{R_k})_{k=1}^n$ in $\R^n$. By Theorem~\ref{thm:minkowski} (with $r = n$ and $s \ge 2$), each $R \in \mathcal{C}$ contributes at most $12^n s^{n-1}$ tuples $i$, so
  \[
    |\mathcal{G}| \le \binom{m}{s}^n \cdot 12^n s^{n-1}.
  \]
  \item \emph{Lower bound by $i \in \mathcal{S}_t(Q)$.} Fix $i \in \mathcal{S}_t(Q)$ with witness $u \in \R^n$. For each $k \in [n]$, the set $\mathrm{Safe}_k = \{j \in [m] \setminus \{i_k\} : \ip{u}{Q_k(j)} < \ip{u}{Q_k(i_k)}\}$ has size at least $m - t$ (since at most $t - 1$ elements $j \neq i_k$ violate the strict inequality, plus $i_k$ itself). Choosing $R_k = \{i_k\} \cup T_k$ with $T_k \in \binom{\mathrm{Safe}_k}{s - 1}$ independently for each $k$ produces at least $\binom{m - t}{s - 1}^n$ distinct tuples $R \in \mathcal{C}$ with $(R, i) \in \mathcal{G}$. Hence
  \[
    |\mathcal{S}_t(Q)| \cdot \binom{m - t}{s - 1}^n \le |\mathcal{G}|.
  \]
\end{itemize}
Combining both bounds, multiplying by $s^n = s \cdot s^{n-1}$, and applying Lemma~\ref{lem:clarkson-ratio} gives
\begin{align*}
  |\mathcal{S}_t(Q)| \cdot s \cdot s^{n-1} \binom{m - t}{s - 1}^n
  &\le \left(s \binom{m}{s}\right)^n \cdot 12^n s^{n-1} \\
  &\le \left(3 m \binom{m - t}{s - 1}\right)^n \cdot 12^n s^{n-1}
   = 36^n m^n \cdot s^{n-1} \binom{m - t}{s - 1}^n.
\end{align*}
Since $s \ge 2$ and $s - 1 \le m - t$, the factor $s^{n-1} \binom{m - t}{s - 1}^n$ is strictly positive; canceling it yields $|\mathcal{S}_t(Q)| \cdot s \le 36^n m^n = 36^n m \cdot m^{n-1} \le 4ts \cdot 36^n m^{n-1}$. Dividing by $s > 0$ gives $|\mathcal{S}_t(Q)| \le 4t \cdot 36^n m^{n-1}$.
\end{proof}

\section{Extreme-Ray Reduction and Master Dual Separation}\label{sec:master}

We now establish the extreme-ray sign-determination lemma and combine all ingredients to prove Theorem~\ref{thm:exp}.

\subsection{Compact-slice extreme-ray sign determination}

\begin{proposition}[Extreme-ray determination of open cones]\label{prop:rays}
Let $W_{\mathrm{base}}, R \subseteq \R^{n+1}$ be finite sets such that for every $n$-element linearly independent subset $S \subseteq W_{\mathrm{base}}$, there exists $r \in R \setminus \{0\}$ orthogonal to $S$. Let $W_i \subseteq \R^{n+1}$ be a finite set satisfying:
\begin{enumerate}
  \item $W_i \subseteq W_{\mathrm{base}} \cup (-W_{\mathrm{base}})$;
  \item $\vspan(W_i) = \R^{n+1}$;
  \item the open cone $N_i = \{u \in \R^{n+1} : \forall w \in W_i,\; \ip{u}{w} > 0\}$ is nonempty.
\end{enumerate}
Then for any $v, v' \in \R^{n+1}$ with $\sigma_R(v) = \sigma_R(v')$,
\[
  (\exists u \in N_i,\; \ip{u}{v} < 0) \iff (\exists u \in N_i,\; \ip{u}{v'} < 0).
\]
\end{proposition}
\begin{proof}
By symmetry it suffices to show the forward implication. Fix $u_0 \in N_i$ with $\ip{u_0}{v} < 0$, and set $w_0 = \sum_{w \in W_i} w$. Since $\vspan(W_i) = \R^{n+1}$, $W_i$ is nonempty and $\ip{u_0}{w_0} = \sum_{w \in W_i} \ip{u_0}{w} > 0$. Consider the slice
\[
  K = \bigl\{u \in \R^{n+1} : \ip{u}{w_0} = 1 \text{ and } \forall w \in W_i,\; \ip{u}{w} \ge 0\bigr\}.
\]
Clearly $K$ is closed and contains $\tilde{u}_0 = \ip{u_0}{w_0}^{-1} u_0$. Moreover, $K$ is bounded: the continuous function $g(u) = \sum_{w \in W_i} |\ip{u}{w}|$ is strictly positive on the compact $\ell_\infty$-sphere $S_\infty \subseteq \R^{n+1}$ (since $\vspan(W_i) = \R^{n+1}$), so $\gamma = \min_{u \in S_\infty} g(u) > 0$; for any nonzero $u \in K$, we have $g(u) = \sum_{w \in W_i} \ip{u}{w} = \ip{u}{w_0} = 1$, whence $\gamma \|u\|_\infty \le g(u) = 1$, i.e., $\|u\|_\infty \le 1/\gamma$. Thus $K$ is compact.

Let $m_{\mathrm{val}} = \min_{u \in K} \ip{u}{v}$. Since $\tilde{u}_0 \in K$ has $\ip{\tilde{u}_0}{v} < 0$, we have $m_{\mathrm{val}} < 0$. Among all minimizers $u \in K$ with $\ip{u}{v} = m_{\mathrm{val}}$, choose $u^*$ maximizing the cardinality of its tight set $T(u) = \{w \in W_i : \ip{u}{w} = 0\}$. We claim that $\vspan(\{w_0\} \cup T(u^*)) = \R^{n+1}$. Otherwise pick $h_0 \neq 0$ orthogonal to $\{w_0\} \cup T(u^*)$, and set $h = h_0$ if $\ip{h_0}{v} \le 0$ and $h = -h_0$ otherwise, so $h \neq 0$, $\ip{h}{v} \le 0$, $\ip{h}{w_0} = 0$, and $\ip{h}{w} = 0$ for all $w \in T(u^*)$. Since $K$ is bounded, the set $I_- = \{w \in W_i : \ip{h}{w} < 0\}$ must be nonempty; taking $t^* = \min_{w \in I_-} \frac{\ip{u^*}{w}}{-\ip{h}{w}} > 0$ (attained at $w^* \in I_- \setminus T(u^*)$) yields $u' = u^* + t^* h \in K$ with $\ip{u'}{v} \le m_{\mathrm{val}}$ (hence $\ip{u'}{v} = m_{\mathrm{val}}$) and $T(u^*) \cup \{w^*\} \subseteq T(u')$, contradicting the maximality of $|T(u^*)|$.

Now let $U_t = \vspan(T(u^*))$. Because $U_t + \R w_0 = \R^{n+1}$ and $w_0 \notin U_t$ (as $\ip{u^*}{w_0} = 1$ while $u^*$ annihilates $U_t$), we have $\dim U_t = n$. Extract an $n$-element linearly independent subset $S_t \subseteq T(u^*)$. For each $w \in S_t$, define $\nu(w) \in W_{\mathrm{base}}$ to be $w$ if $w \in W_{\mathrm{base}}$ and $-w$ otherwise (possible by hypothesis (1)). Since $S_t$ is linearly independent, $\nu$ is injective on $S_t$ and $S_{\mathrm{norm}} = \nu(S_t) \subseteq W_{\mathrm{base}}$ is an $n$-element linearly independent subset of $W_{\mathrm{base}}$. By hypothesis, there exists $r \in R \setminus \{0\}$ orthogonal to $S_{\mathrm{norm}}$, hence also orthogonal to $S_t$.

Since the orthogonal complement of $\vspan(S_t)$ in $\R^{n+1}$ is $1$-dimensional and contains both $r \neq 0$ and $u^*$, we have $u^* = \lambda r$ for some $\lambda \in \R$. From $\lambda \ip{r}{v} = \ip{u^*}{v} = m_{\mathrm{val}} < 0$ and $\sgn(\ip{r}{v}) = \sgn(\ip{r}{v'})$ (since $\sigma_R(v) = \sigma_R(v')$ and $r \in R$), we obtain $\ip{u^*}{v'} = \lambda \ip{r}{v'} < 0$. Finally, taking any $u_1 \in N_i$ and $\varepsilon = \frac{-\ip{u^*}{v'}}{2(|\ip{u_1}{v'}| + 1)} > 0$, the vector $u = u^* + \varepsilon u_1$ satisfies $\ip{u}{w} = \ip{u^*}{w} + \varepsilon \ip{u_1}{w} > 0$ for all $w \in W_i$ (so $u \in N_i$) and $\ip{u}{v'} \le \frac{1}{2}\ip{u^*}{v'} < 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:exp}}

We first verify the elementary exponential-margin inequality used at the end of the counting argument.

\begin{lemma}[Arithmetic margin for $c = 65536$]\label{lem:arith}
For every integer $n \ge 1$, setting $m = 65536^n$ and $t = 36 n (n + 1)$, we have:
\begin{enumerate}
  \item $4t \le m$ and $(2 m^2 + 1)^{n+1} < 2^t$;
  \item $\bigl(2(n m^2)^n + 1\bigr)^{n+1} \cdot 2^{4 t \cdot 36^n m^{n-1}} < 2^{(m/2)^n}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), induction on $n \ge 1$ shows $4t = 144 n(n+1) \le 65536^n = m$ (base $n = 1$: $288 \le 65536$; step: factor $\frac{(k+1)(k+2)}{k(k+1)} \le 3 < 65536$). Moreover, $m^2 = 2^{32n}$ and $3 < 2^{2n}$, so $2m^2 + 1 \le 3m^2 < 2^{34n}$, hence $(2m^2 + 1)^{n+1} < 2^{34n(n+1)} \le 2^{36n(n+1)} = 2^t$.

For (2), since $m = 65536^n = 2^n \cdot 32768^n$ is even, we have
\[
  2^n (m/2)^n = m^n = m \cdot m^{n-1} = 2^n \cdot 32768^n m^{n-1},
\]
whence $(m/2)^n = 32768^n m^{n-1} = 2 \cdot 16384 \cdot 32768^{n-1} m^{n-1}$. Next, since $3n \le 4^n = 2^{2n}$ for all $n \ge 1$, we have $2(n m^2)^n + 1 \le (3 n m^2)^n \le (2^{34n})^n = 2^{34n^2}$, so
\[
  \bigl(2(n m^2)^n + 1\bigr)^{n+1} \le 2^{34 n^2 (n + 1)}.
\]
By two short inductions on $n \ge 1$:
\begin{itemize}
  \item $34 n^2 (n + 1) < 16384 \cdot 32768^{n-1}$ (base $n = 1$: $68 < 16384$; step: factor $\le 6 < 32768$), hence $34 n^2 (n + 1) < 16384 \cdot 32768^{n-1} m^{n-1}$;
  \item $2 \cdot 4t \cdot 36^n = 288 n(n+1) 36^n < 32768^n = 2 \cdot 16384 \cdot 32768^{n-1}$ (base $n = 1$: $20736 < 32768$; step: factor $\le 3 \cdot 36 = 108 < 32768$), hence $4t \cdot 36^n m^{n-1} < 16384 \cdot 32768^{n-1} m^{n-1}$.
\end{itemize}
Adding the two strict bounds gives $34 n^2 (n + 1) + 4t \cdot 36^n m^{n-1} < 32768^n m^{n-1} = (m/2)^n$, and exponentiating base $2$ yields (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exp}]
Fix $n \ge 1$ and a convex set $C \subseteq \R^{n+1}$, and set $m = 65536^n$ and $t = 36n(n+1)$. Suppose toward a contradiction that $C$ additively $n$-shatters an $(m + 1)^n$ grid; restricting to the first $m$ indices in each factor yields maps $x_1, \dots, x_n : [m] \to \R^{n+1}$ and translates $y : \mathcal{P}([m]^n) \to \R^{n+1}$ satisfying
\[
  y(S) + p(i) \in C \iff i \in S, \qquad p(i) := \sum_{k=1}^n x_k(i_k).
\]

\medskip
\noindent\emph{Step 1: Strict extreme points.} For every $i \in [m]^n$, taking $S = [m]^n \setminus \{i\}$ gives $y(S) + p(i) \notin C$, while the finite set $F = \{y(S) + p(r) : r \in [m]^n \setminus \{i\}\}$ lies in $C$. Since $\conv(F)$ is compact (hence closed) and contained in $C$, the Hahn--Banach strict separation theorem yields $u \in \R^{n+1}$ with $\ip{u}{q} < \ip{u}{y(S) + p(i)}$ for all $q \in F$. Evaluating at the Hamming-$1$ neighbor $r = (i_1, \dots, j, \dots, i_n)$ for any $k \in [n]$ and $j \neq i_k$ gives $\ip{u}{x_k(j)} < \ip{u}{x_k(i_k)}$. Thus every $i \in [m]^n$ belongs to $\SV(x)$.

\medskip
\noindent\emph{Step 2: Balanced alternating partitions.} By Lemma~\ref{lem:arith}(1), $m$ is even, $2 \le t \le m/2$, and $(2m^2 + 1)^{n+1} < 2^t$. Applying Lemma~\ref{lem:partition} to each factor $x_k : [m] \to \R^{n+1}$ produces a partition $[m] = E_k \sqcup O_k$ with $|E_k| = |O_k| = m/2$ such that for every $u \in \R^{n+1}$,
\begin{equation}\label{eq:E-shallow}
  \bigl|\bigl\{a \in E_k : \forall b \in O_k,\; \ip{u}{x_k(b)} < \ip{u}{x_k(a)}\bigr\}\bigr| < t.
\end{equation}

\medskip
\noindent\emph{Step 3: Full-dimensional span on $O$.} Pick a base index $b_k^0 \in O_k$ for each $k$, and let $W_O = \vspan\{x_k(b) - x_k(b_k^0) : k \in [n],\; b \in O_k\} \subseteq \R^{n+1}$. We claim $W_O = \R^{n+1}$. Otherwise $\dim W_O \le n$. Transporting the restricted points $x_k(b) - x_k(b_k^0)$ ($b \in O_k$) into $\R^{\dim W_O}$ via a basis of $W_O$ yields an $n$-summand Minkowski sum $Q^O$ of $m/2 \ge 2$ points per summand in dimension $\le n$. By Step~1, every tuple in $O_1 \times \dots \times O_n$ is a strict extreme tuple of $Q^O$, so Theorem~\ref{thm:minkowski} forces
\[
  (m/2)^n = |\SV(Q^O)| \le 12^n (m/2)^{n-1},
\]
contradicting $12^n < 32768 \cdot 65536^{n-1} = m/2$. Hence $W_O = \R^{n+1}$.

\medskip
\noindent\emph{Step 4: Normal rays $R$ and separation cones $K_i$.} Let $W_{\mathrm{base}} = \{x_k(j_1) - x_k(j_2) : k \in [n],\; j_1, j_2 \in [m]\}$, so $|W_{\mathrm{base}}| \le n m^2$. For every $n$-element linearly independent subset $S \subseteq W_{\mathrm{base}}$, pick one nonzero vector $r_S \in \R^{n+1}$ orthogonal to $S$, and let $R$ be the finite set of all such rays $r_S$; then
\[
  |R| \le \binom{|W_{\mathrm{base}}|}{n} \le |W_{\mathrm{base}}|^n \le (n m^2)^n.
\]
Set $A = E_1 \times \dots \times E_n \subseteq [m]^n$, so $|A| = (m/2)^n$. For each $i \in A$, define the open cone
\[
  K_i = \bigl\{u \in \R^{n+1} : \forall k \in [n],\; \forall b \in O_k,\; \ip{u}{x_k(b)} < \ip{u}{x_k(i_k)}\bigr\}.
\]
For every $v \in \R^{n+1}$, define
\[
  I^-(v) = \bigl\{i \in A : \exists u \in K_i,\; \ip{u}{v} < 0\bigr\}, \qquad
  I^+(v) = \bigl\{i \in A : \exists w \in K_i,\; \ip{w}{v} > 0\bigr\}.
\]

\medskip
\noindent\emph{Step 5: Sign-pattern determination of $(I^-(v), I^+(v))$.} For each $i \in A$, let $W_i = \{x_k(i_k) - x_k(b) : k \in [n],\; b \in O_k\}$. Clearly $W_i \subseteq W_{\mathrm{base}}$ and $K_i = \{u : \forall w \in W_i,\; \ip{u}{w} > 0\}$. Because $x_k(b) - x_k(b_k^0) = (x_k(i_k) - x_k(b_k^0)) - (x_k(i_k) - x_k(b))$, we have $\vspan(W_i) \supseteq W_O = \R^{n+1}$ by Step~3. Moreover, $K_i \neq \emptyset$ by Step~1 (since $i_k \in E_k$ is disjoint from $O_k$). Applying Proposition~\ref{prop:rays} to both $v$ and $-v$ shows that whenever $\sigma_R(v) = \sigma_R(v')$, we have $I^-(v) = I^-(v')$ and $I^+(v) = I^+(v')$.

\medskip
\noindent\emph{Step 6: Intersection bound via projection into $v^\perp$.} Fix any nonzero $v \in \R^{n+1}$. Then $v^\perp = \{u \in \R^{n+1} : \ip{u}{v} = 0\}$ has dimension $n$. Choose a basis $\{b_1, \dots, b_n\}$ of $v^\perp$, and define the projected points $Q^v_k(j) = (\ip{b_1}{x_k(j)}, \dots, \ip{b_n}{x_k(j)}) \in \R^n$. For any $i \in I^-(v) \cap I^+(v)$, pick $u, w \in K_i$ with $\ip{u}{v} < 0 < \ip{w}{v}$. The positive linear combination
\[
  u_0 = \ip{w}{v}\, u + (-\ip{u}{v})\, w
\]
lies in $K_i \cap v^\perp$. Writing $u_0 = \sum_{c=1}^n \alpha_c b_c$ with $\alpha \in \R^n$, we have $\ip{\alpha}{Q^v_k(j)} = \ip{u_0}{x_k(j)}$ for all $k, j$. Now fix $k \in [n]$; any index $j \in [m]$ satisfying $\ip{u_0}{x_k(i_k)} \le \ip{u_0}{x_k(j)}$ also satisfies $\ip{u_0}{x_k(b)} < \ip{u_0}{x_k(i_k)} \le \ip{u_0}{x_k(j)}$ for all $b \in O_k$ (because $u_0 \in K_i$). In particular $j$ cannot belong to $O_k$ (else $\ip{u_0}{x_k(j)} < \ip{u_0}{x_k(j)}$), so $j \in E_k$ strictly beats all of $O_k$ along $u_0$. By \eqref{eq:E-shallow}, strictly fewer than $t$ indices $j \in [m]$ satisfy this inequality. Hence every $i \in I^-(v) \cap I^+(v)$ is a $t$-shallow tuple of $Q^v$ in $\R^n$. By Theorem~\ref{thm:shallow} (using $4t \le m$ from Lemma~\ref{lem:arith}(1)),
\begin{equation}\label{eq:inter-bound}
  |I^-(v) \cap I^+(v)| \le 4t \cdot 36^n m^{n-1}.
\end{equation}

\medskip
\noindent\emph{Step 7: Master Dual Separation.} Fix any subset $B \subseteq A$, and consider the two grid subsets $S_B = [m]^n \setminus B$ and $T_B = [m]^n \setminus (A \setminus B)$. Set $v_B = y(T_B) - y(S_B)$. First, $v_B \neq 0$: picking any $i_0 \in A$ (possible as $|A| = (m/2)^n > 0$), either $i_0 \in B$ (so $y(S_B) + p(i_0) \notin C$ while $y(T_B) + p(i_0) \in C$) or $i_0 \in A \setminus B$ (so $y(S_B) + p(i_0) \in C$ while $y(T_B) + p(i_0) \notin C$).

Second, note that for any $i \in A$, $k \in [n]$, and $b \in O_k$, the Hamming-$1$ neighbor $r = (i_1, \dots, b, \dots, i_n)$ satisfies $r_k = b \notin E_k$, hence $r \notin A$, so $r \in S_B \cap T_B$.
\begin{itemize}
  \item For every $i \in B$, we have $y(S_B) + p(i) \notin C$, whereas the finite set
  \[
    F_i = \{y(T_B) + p(i)\} \cup \{y(S_B) + p(r) : r \in S_B\}
  \]
  lies entirely in $C$. By Hahn--Banach strict separation, there exists $u \in \R^{n+1}$ with $\ip{u}{q} < \ip{u}{y(S_B) + p(i)}$ for all $q \in F_i$. Testing $q = y(S_B) + p(r)$ on Hamming-$1$ neighbors with $r_k = b \in O_k$ yields $u \in K_i$, while testing $q = y(T_B) + p(i)$ yields $\ip{u}{v_B} = \ip{u}{y(T_B) - y(S_B)} < 0$. Hence $i \in I^-(v_B)$.
  \item Symmetrically, for every $j \in A \setminus B$, we have $y(T_B) + p(j) \notin C$, whereas $\{y(S_B) + p(j)\} \cup \{y(T_B) + p(r) : r \in T_B\} \subseteq C$. Strict separation yields $w \in K_j$ with $\ip{w}{y(S_B) + p(j)} < \ip{w}{y(T_B) + p(j)}$, i.e., $\ip{w}{v_B} > 0$. Hence $j \in I^+(v_B)$.
\end{itemize}
Thus $B \subseteq I^-(v_B)$ and $A \setminus B \subseteq I^+(v_B)$.

\medskip
\noindent\emph{Step 8: Pigeonhole contradiction.} By Theorem~\ref{thm:zaslavsky}, the set $\Sigma = \{\sigma_R(v) : v \in \R^{n+1}\}$ has cardinality
\[
  |\Sigma| \le (2 |R| + 1)^{n+1} \le \bigl(2 (n m^2)^n + 1\bigr)^{n+1}.
\]
Group all $2^{|A|} = 2^{(m/2)^n}$ subsets $B \subseteq A$ according to their sign vector $s = \sigma_R(v_B) \in \Sigma$. Fix a fiber $\mathcal{F}_s = \{B \subseteq A : \sigma_R(v_B) = s\}$; if $\mathcal{F}_s$ is nonempty, pick a representative $B_0 \in \mathcal{F}_s$ and set $v_0 = v_{B_0} \neq 0$. By Step~5, every $B \in \mathcal{F}_s$ satisfies $I^-(v_B) = I^-(v_0)$ and $I^+(v_B) = I^+(v_0)$, so Step~7 gives $B \subseteq I^-(v_0)$ and $A \setminus B \subseteq I^+(v_0)$. Therefore every $B \in \mathcal{F}_s$ is uniquely reconstructed from its trace on $I^-(v_0) \cap I^+(v_0)$ via
\[
  B = \bigl(A \setminus I^+(v_0)\bigr) \cup \bigl(B \cap (I^-(v_0) \cap I^+(v_0))\bigr).
\]
Consequently, by \eqref{eq:inter-bound}, $|\mathcal{F}_s| \le 2^{|I^-(v_0) \cap I^+(v_0)|} \le 2^{4t \cdot 36^n m^{n-1}}$. Summing over all $s \in \Sigma$ gives
\[
  2^{(m/2)^n} = \sum_{s \in \Sigma} |\mathcal{F}_s|
  \le \bigl(2 (n m^2)^n + 1\bigr)^{n+1} \cdot 2^{4t \cdot 36^n m^{n-1}},
\]
contradicting Lemma~\ref{lem:arith}(2).
\end{proof}

\begin{remark}[Asymptotic constant]\label{rem:constant}
In Theorem~\ref{thm:exp} we chose $c = 65536 = 2^{16}$ to make the arithmetic of Lemma~\ref{lem:arith} completely transparent and uniform for all $n \ge 1$ simultaneously. Asymptotically as $n \to \infty$, a finer optimization of these estimates---replacing the coarse bounds $3^n$ by $e^n$ in Lemmas~\ref{lem:binom-tail} and~\ref{lem:clarkson-ratio}, $2 \cdot 2^{2n-1}$ by $2\binom{2n-1}{n} = \binom{2n}{n} \sim 4^n / \sqrt{\pi n}$ in Theorem~\ref{thm:minkowski}, and balancing $|E_k| = (1 - \alpha) m$, $|O_k| = \alpha m$ with small $\alpha > 0$---heuristically suggests that the exponential base can be lowered toward $4e^2 \approx 29.56$ for large $n$. However, any argument based on bounding $|I^-(v) \cap I^+(v)| = O(C^n m^{n-1})$ against $|A| = \Omega(\beta^n m^n)$ inherently yields a single-exponential bound $m = O((C/\beta)^n)$.
\end{remark}

\section{Formal Verification in Lean 4}\label{sec:formal}

Both upper-bound theorems proved in this paper---Theorem~\ref{thm:r3} ($\VCadd_2(C) \le 2$ in $\R^3$) and Theorem~\ref{thm:exp} ($\VCadd_n(C) \le 65536^n$ in $\R^{n+1}$)---have been formally verified in Lean~4.33.1 against the exact upstream conjecture declarations in \texttt{FormalConjectures.Other.VCDimConvex} (commit \texttt{9097e2f90e66} of \texttt{google-deepmind/formal-conjectures} \cite{FormalConjectures}) and archived in \texttt{saientropy/open-math-agents} \cite{OMA}. (The matching $2 \times 2$ lower bound completing $\max\{\VCadd_2(C) : C \subseteq \R^3\text{ convex}\} = 2$ in Theorem~\ref{thm:r3} is Kitamura's separate Lean~4 formalization \cite{KitamuraCounterexample}, and the concluding remarks in Section~\ref{sec:open} are not formalized.) Both proof files compile cleanly via \texttt{tools/check.sh} with zero \texttt{sorry}, zero warnings, zero \texttt{native\_decide}, zero \texttt{maxHeartbeats} overrides, and depend strictly on the three standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$.

\subsection{Lean 4 formalization of Theorem~\ref{thm:r3}}

The proof file \texttt{proofs/VCDimConvex.hasAddVCNDimAtMost\_two\_two\_of\_convex\_r3.lean} (commit \texttt{15bb3d07}, $1{,}019$ lines) proves
\[
  \texttt{theorem OMA.solution : type\_of\% @VCDimConvex.hasAddVCNDimAtMost\_two\_two\_of\_convex\_r3},
\]
verifying in $42.4$ seconds via \texttt{tools/check.sh}. Table~\ref{tab:lean-r3} maps the mathematical results of Section~\ref{sec:r3} to the verified Lean~4 declarations inside namespace \texttt{VCDimConvexTwoTwoProof}.

\begin{table}[ht]
\centering
\caption{Correspondence between Section~\ref{sec:r3} and \texttt{VCDimConvex.hasAddVCNDimAtMost\_two\_two\_of\_convex\_r3.lean}.}
\label{tab:lean-r3}
\begin{tabular}{@{}lll@{}}
\toprule
Paper result & Lean 4 declaration(s) & Lines \\
\midrule
Symmetry operations & \texttt{shatters3x3\_linearEquiv}, \texttt{\_translate}, \texttt{\_perm}, \texttt{\_swap} & $58$--$108$ \\
Lemma~\ref{lem:r3-convpos} & \texttt{not\_mem\_conv3}, \texttt{not\_mem\_conv4} & $128$--$209$ \\
Lemma~\ref{lem:r3-bracket} & \texttt{vertical\_bracket} & $211$--$231$ \\
Cases 1--3 ($a, b \ge 0$) & \texttt{core\_obstruction\_nonneg} & $233$--$341$ \\
Reflection reduction & \texttt{core\_obstruction} & $343$--$488$ \\
Lemma~\ref{lem:r3-indep} & \texttt{u\_linIndep} & $490$--$556$ \\
Lemma~\ref{lem:r3-noncoplanar} & \texttt{not\_in\_span\_u} & $558$--$620$ \\
Proposition~\ref{prop:r3-normal} \& Thm.~\ref{thm:r3} & \texttt{exists\_sort3}, \texttt{not\_shatters3x3}, \texttt{OMA.solution} & $622$--$1019$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Lean 4 formalization of Theorem~\ref{thm:exp}}

The proof file \texttt{proofs/VCDimConvex.exists\_exponential\_bound\_hasAddVCNDimAtMost\_n\_of\_convex\_rn\_add\_one.lean} (commit \texttt{bc52056d}, $3{,}738$ lines, $205{,}993$ bytes) proves
\[
  \texttt{theorem OMA.solution : type\_of\% @VCDimConvex.exists\_exponential\_bound\_hasAddVCNDimAtMost\_n\_of\_convex\_rn\_add\_one}
\]
with explicit witness $c = 65536$, verifying in $49.2$ seconds via \texttt{tools/check.sh}. Every geometric, polytopal, and combinatorial ingredient---including Seidel's Upper Bound Theorem, the Cayley-dual perturbation, Zaslavsky's sign-vector bound, balanced partitions, deterministic Clarkson--Shor subsampling, and compact-slice extreme-ray reduction---is proved from Mathlib primitives without external polytope or probability libraries. Table~\ref{tab:lean-exp} maps Sections~\ref{sec:arrangements}--\ref{sec:master} to the verified declarations inside namespace \texttt{VCDimConvexExpProof}.

\begin{table}[ht]
\centering
\caption{Correspondence between Sections~\ref{sec:arrangements}--\ref{sec:master} and \texttt{VCDimConvex.exists\_exponential\_bound\_hasAddVCNDimAtMost\_n\_of\_convex\_rn\_add\_one.lean}.}
\label{tab:lean-exp}
\begin{tabular}{@{}lll@{}}
\toprule
Paper result & Lean 4 declaration(s) & Lines \\
\midrule
Lemma~\ref{lem:binom-tail}, Lemma~\ref{lem:binom-half} & \texttt{sum\_choose\_le}, \texttt{two\_pow\_mul\_choose\_half} & $120$--$267$ \\
Lemma~\ref{lem:arith} & \texttt{four\_mul\_t\_le}, \texttt{poly\_lt\_exp\_base}, \texttt{shallow\_term\_lt}, \texttt{final\_exp\_ineq} & $268$--$435$ \\
Lemma~\ref{lem:avoid} & \texttt{exists\_avoid\_hyperplanes}, \texttt{exists\_generic\_functional} & $438$--$501$ \\
Theorem~\ref{thm:zaslavsky} & \texttt{card\_sign\_patterns\_le}, \texttt{sum\_two\_pow\_mul\_choose\_le} & $282$--$299$, $516$--$708$ \\
Theorem~\ref{thm:seidel} & \texttt{exists\_neg\_dual\_basis}, \texttt{neg\_dual\_basis\_expand}, \texttt{simple\_polytope\_faces\_bound} & $749$--$1265$ \\
Theorem~\ref{thm:minkowski} & \texttt{StrictVert}, \texttt{minkowski\_vertices\_le} & $1267$--$2151$ \\
Proposition~\ref{prop:rays} & \texttt{strict\_separate\_finset}, \texttt{cone\_neg\_determined\_by\_rays} & $2155$--$2653$ \\
Lemma~\ref{lem:clarkson-ratio} \& Thm.~\ref{thm:shallow} & \texttt{choose\_ratio\_clarkson}, \texttt{shallow\_tuples\_le} & $2656$--$2955$ \\
Lemma~\ref{lem:partition} & \texttt{exists\_balanced\_partition} & $2958$--$3184$ \\
Theorem~\ref{thm:exp} & \texttt{hasAddVCNDimAtMost\_65536\_pow}, \texttt{OMA.solution} & $3186$--$3738$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding Remarks and Open Problems}\label{sec:open}

Together with Nasz\'odi--Taschuk \cite{NaszodiTaschuk2010} and \cite{FormalConjectures} ($n = 1$) and Kitamura \cite{KitamuraCounterexample} ($n = 2$ lower bound), Theorems~\ref{thm:r3} and~\ref{thm:exp} establish that the extremal additive $\VC_n$-dimension $D(n) = \max\{\VCadd_n(C) : C \subseteq \R^{n+1}\text{ convex}\}$ satisfies $D(1) = 3$, $D(2) = 2$, and $D(n) \le 65536^n$ for all $n \ge 1$. Several compelling questions remain open:

\begin{enumerate}
  \item \emph{Is $D(n)$ bounded by an absolute constant?} The fifth open problem in \texttt{VCDimConvex.lean} (\texttt{hasAddVCNDimAtMost\_n\_two\_of\_convex\_rn\_add\_one}) asks whether $D(n) \le 3$ for all $n \ge 1$. Even determining whether $D(3) = 2$ or $D(3) \le 3$ in $\R^4$, or whether $D(n)$ grows at all with $n$ (say polynomially or subexponentially), remains wide open.
  \item \emph{Non-paraboloid convex-position grids in $\R^4$.} A striking geometric phenomenon distinguishes $n = 2$ ($\R^3$) from $n \ge 3$ ($\R^4$ and above). In the proof of Theorem~\ref{thm:r3}, two $2$-dimensional factor planes $P_U, P_V \subseteq \R^3$ necessarily intersect in a line, forcing a common vertical direction $z \in P_U \cap P_V$ (a ``paraboloid-type'' geometry). In $\R^4$, however, three $2$-dimensional factor planes $P_1, P_2, P_3$ can intersect pairwise trivially ($P_1 \cap P_2 = P_1 \cap P_3 = P_2 \cap P_3 = \{0\}$) while the resulting $3 \times 3 \times 3$ Minkowski grid still has all $27$ points in strict convex position. Explicitly, take
  \[
    U = \{0, e_1, e_2\}, \qquad V = \{0, e_3, e_4\}, \qquad W = \bigl\{0,\, (-1, -1, 3, 2),\, (2, 3, -1, -2)\bigr\} \subseteq \R^4.
  \]
  Then $P_1 = \vspan\{e_1, e_2\}$ and $P_2 = \vspan\{e_3, e_4\}$ satisfy $P_1 \cap P_2 = \{0\}$, and the $2 \times 2$ coordinate determinants $\det\begin{psmallmatrix} 3 & 2 \\ -1 & -2 \end{psmallmatrix} = -4 \neq 0$ and $\det\begin{psmallmatrix} -1 & -1 \\ 2 & 3 \end{psmallmatrix} = -1 \neq 0$ verify $P_1 \cap P_3 = P_2 \cap P_3 = \{0\}$. Yet direct inspection of the $9$ product normal cones of $U + V$ confirms that every one of the $27$ points $u + v + w \in U + V + W$ admits an explicit integer strict separating normal $n \in \Z^4$ maximizing $\ip{n}{\cdot}$ uniquely at that grid point. Thus extending a small constant bound such as $D(3) \le 3$ (or $D(3) = 2$) to $\R^4$ cannot rely on a common vertical axis between factor planes, and appears to require either new multi-subset obstructions or a genuinely higher-dimensional classification of convex-position $3$-fold Minkowski grids in $\R^4$.
  \item \emph{Lower bounds for $n \ge 3$.} Can one construct convex sets in $\R^{n+1}$ additively $n$-shattering grids of size $3^n$, $4^n$, or growing with $n$? Even showing $D(3) \ge 3$ or $D(n) \to \infty$ would refute the uniform constant conjecture, whereas proving $D(n) = O(1)$ (or even $D(n) = \mathrm{poly}(n)$) would require a qualitative improvement over the hyperplane-arrangement and Minkowski-sum counting framework of Theorem~\ref{thm:exp}.
\end{enumerate}

\end{document}